\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,graphicx,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Learning with noisy products},
pdfsubject={Learning theory, tensor approximation and computation}}
\newcommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}}
\renewcommand{\texttt}[1]{\textsf{#1}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How many examples and noisy products\\[2pt]does learning require?\par}
\vspace{.42em}
{\large A joint law for passive supervision and computation with shared indices\par}
\vspace{.48em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
Consider a learner that sees noisy scalar labels of a function of several independent inputs. At evaluation it may apply arbitrary nonlinear features separately to each input. It can combine the inputs through products whose gains have diagonal conditional covariance, followed by a linear readout. We study a family indexed by repeated copies of labels at different inputs, including triangles of matrix entries. A label assignment has a known coefficient magnitude and an unknown sign. For the \(n\)-fold product distribution \(p^n\) of squared magnitudes, the minimax squared risk with \(m\) examples and \(R\) products equals

\[
 \Pr\!\left\{-\log p^n(S^n)>
 \min\!\left(\log m,\ \log R+\tfrac12\log n\right)\right\}
 +O(n^{-1/2}),
\]

uniformly over both budgets when the information variance is positive. Here \(S^n\sim p^n\), all logarithms are base two, and the sign of every complete assignment is independently selectable by the teacher. At fixed nontrivial error the two budgets agree in their first two orders. The required number of examples exceeds the required number of product evaluations by a factor of order \(\sqrt n\). We also identify the two error exponents and give nonasymptotic bounds for known tensors. For arbitrary positive constant product noise, even the known dense matrix product under independent isotropic inputs requires a cubic number of products to beat zero by a constant fraction. A noiseless model of disjoint skills shares the central threshold but can have much smaller error above it.
When the signs factor across levels, a linear number of examples suffices while the noisy execution cost stays exponential. Under a rank condition on the shared inputs we give the joint transition with a uniform $O(n^{-1/2})$ remainder. For recursive matrix products we distinguish common shrinkage, separate readout weights and replication. At hidden dimension two the tight-frame bound holds with equality at one extra product exactly for rectangular masks. These results concern a specified interface between views. Arbitrary circuits and floating-point hardware require separate analyses.
\end{abstract}

\section{A question about what the machine can retain}\label{a-question-about-what-the-machine-can-retain}

A short algebraic formula can represent a calculation using cancellation. An optimal predictor trained to tolerate its own noisy intermediate values can prefer a much longer formula. Conversely, a table with many possible interactions can be easy to approximate if most energy lies on a small number of interactions. Which measure of complexity governs this effect? And how much training data is needed to exploit it?

Three familiar answers are algebraic rank, the number of coordinates needed to cover a given mass, and the ordinary nuclear norm. They describe different experiments. Here the answer at finite dimensions is a tradeoff between approximation error and nuclear norm. The amount of training data enters through a second tradeoff involving how reliably a single coefficient can be inferred. We prove that the two tradeoffs are simultaneously attainable to third order for a broad structured family.

For example, suppose there are three tables of input features, and the output is a scalar

\[
 F_\theta(X,Y,Z)=
 \sum_{i,h,j}\theta_{ihj}\sqrt{p_{ihj}}\,X_{ih}Y_{hj}Z_{ij}.
\]

The entries of each table are independent fair signs, the three tables are independent, \(p\) is any distribution, and \(\theta_{ihj}\in\{-1,1\}\). Observing the tables and one noisy scalar is the entire training example. The learner can use features such as nonlinear functions of all of \(X\), but may not inspect \(Y,Z\) in choosing the value of an \(X\) feature at test time. Asking for independent gains at inference models a particular constraint on the fused computation. Its consequences differ from those of putting a constraint on the linear dimension of a single table.

\subsection{Contributions and antecedents}\label{contributions-and-antecedents}

Derksen's diagonal singular value decomposition already establishes the nuclear-norm identities behind matrix multiplication {[}1{]}. Dai and Lim {[}2{]} relate numerical stability bounds to this norm. Mianjy and Arora {[}3{]} identify a scaled squared nuclear norm as the convex envelope of a regularizer induced by dropout in linear networks. Liu {[}4{]} treats precision exponents at fixed dimensions and the independent product dropout law. Equalizing coefficient energies among implementations of small fast products has recent sharp results {[}5{]}. Classical source coding {[}6,7{]}, entropy expansions {[}8{]}, and average-case tensor approximation {[}9{]} already contain central quantile formulas and square-root prefactors. The present argument uses those ingredients. Its specific conclusions concern the \textbf{joint minimax risk of a noisy, learned, separable computation}, its two exponents, and finite equality under a mask. A more detailed audit in the companion archive distinguishes these from neighboring claims.

Sections~\ref{precision}--\ref{attention} vary the precision, teacher and target. First we let the gain variance decrease and permit biased readout of recursive matrix products. Then we constrain the signs to a small family but retain every fused input table. Finally we consider a fixed subset of query--key scores, and fit a small two-view product model by stochastic gradient descent (SGD). These experiments separate three resources that counts of parameters tend to conflate, namely samples, access to input entries and products with independent gains.

\subsection{Definitions}\label{definitions}

All spaces and coefficients are real. There are finitely many sites \(v\) and finitely many index variables \(e\). Each variable takes values in a finite alphabet and is visible at a specified set of \textbf{at least two different sites}. Write \(s\) for an assignment of the variables, \(s_v\) for its restriction to the variables at site \(v\), and \(\mathcal S\) for any allowed subset of assignments. There is no independence assumption on variables under the coefficient law \(p\) on \(\mathcal S\). Remove zero masses. Define \(t_s=\sqrt{p_s}\).

In the \textbf{statistical problem}, the actual observed input at site \(v\) consists of independent Rademacher entries \(X_{v,a}\), one per local index tuple \(a\). Entries are independent across sites too. Put

\[
 \phi_s(X)=\prod_v X_{v,s_v},\qquad
 F_\theta(X)=\sum_s \theta_s t_s\phi_s(X).
\]

The functions \(\phi_s\) are orthonormal, so the energy \(\mathbb E F_\theta^2\) is one. A learner knows the assignment pattern and \(p\) and receives \(m\) iid examples \((X,Y)\) with \(Y=F_\theta(X)+\sigma Z\), where \(Z\) is an independent standard Gaussian and \(\sigma>0\). The target is the clean prediction on a new input. The risk does not include label noise at evaluation.

After training, the learner selects \(R\) products and predicts

\[
 \widehat F(X)=\sum_{r=1}^R \xi_r c_r\prod_v f_{vr}(X_v).
\]

Each site function can be arbitrary and learned. Given the training set, all learner randomness, the fitted functions and the current inputs, the scalar gains have conditional mean vector \(\mathbf 1\) and conditional covariance \(v_0 I\) for a constant \(v_0>0\). Fresh independent gains of this mean and variance suffice. The subscript in \(v_0\) distinguishes the variance from a site. All results allow external randomness independent of the test input and gains. Inverted dropout with keep probability \(1/(1+v_0)\) is one implementation. The gains are unobserved. One product means one such term, regardless of its number of factors. Fused products have a single gain. Feature work, training time, parameter count and the cost of linear readout are uncharged. The results place no restriction on neuron counts in unrestricted networks or on communication in other models.

We use \(L(m,R)=\inf_{\rm learners}\sup_\theta\mathbb E(\widehat F-F_\theta)^2\). For the sequence of problems indexed by \(n\), take the law on strings of assignments to be \(p^n\), keep the same sites, and give each site independent entries indexed by its entire string of local tuples. Allow an arbitrary sign per complete string, with no factorization constraint. The number of unknown signs can be exponential. Write \(L_n(m,R)\) for this risk.

\section{The joint law}\label{the-joint-law}

Let \(I=-\log p_S\) with \(S\sim p\), \(H=\mathbb E I\), \(V=\operatorname{Var}(I)\), and \(I_n\) a sum of \(n\) independent copies of \(I\).

\noindent\textbf{Theorem 1.} For fixed \(p\) of finite support with \(V>0\), and fixed \(\sigma,v_0>0\), for all \(m,R\ge1\),

\[
 \left|L_n(m,R)-\Pr(I_n>b)\right|\le C/\sqrt n,\qquad
 b=\min\{\log m,\ \log R+\tfrac12\log n\}.
 \tag{1}
\]

The constant can depend on the law and the two noise levels but is independent of the budgets and of the incidence pattern.

\noindent\textbf{Corollary 2.} For \(0<\epsilon<1\) write \(z_n=nH+\sqrt{nV}\,\Phi^{-1}(1-\epsilon)\), with \(\Phi\) the standard Gaussian distribution function. There is a constant \(C_\epsilon\) such that risk at most \(\epsilon\) requires both

\[
 \log m\ge z_n-C_\epsilon,\qquad
 \log R\ge z_n-\tfrac12\log n-C_\epsilon.
\]

Increasing both right sides by \(2C_\epsilon\) suffices jointly, up to integer rounding. The same individual orders apply with the other resource unlimited. Thus the minimum two budgets, optimized separately at the same risk, have ratio \(\Theta(\sqrt n)\). The assertion concerns counts in two different units. It does not compare wall times.

\emph{Proof of Corollary 2.} Berry--Esseen gives a uniform \(O(1/\sqrt n)\) cdf error. The limiting density is positive at the stated quantile. Moving the threshold a sufficiently large constant number of bits in either direction absorbs both cdf errors for all large \(n\). The finitely many remaining lengths can be covered by enlarging the constant. \(\square\)

\subsection{A coefficient inequality}\label{a-coefficient-inequality}

For a site function \(f_v\) let \(a_{v,i}=\mathbb E[f_v X_{v,i}]\). The coefficients of a product atom \(A=c\prod_v f_v\) on the target coordinates are \(A_s=c\prod_v a_{v,s_v}\). One has

\[
 \sum_{s\in\mathcal S}|A_s|
 \le |c|\prod_v\|a_v\|_2
 \le |c|\prod_v\|f_v\|_2
 =\|A\|_2 .
 \tag{2}
\]

For the first inequality enlarge the nonnegative sum to all assignments. Eliminate one variable at a time. When \(k\ge2\) factors involve the variable, Hölder with exponents \(k\) bounds the sum over it by the product of their \(\ell_k\) norms, hence by the product of their \(\ell_2\) norms. Each subsequent elimination has all its original incident factors, now possibly partially summed in squared norm. The final norms are the full Frobenius norms. The second inequality is Bessel's. All norms of functions are population norms.

In particular the proof handles completely nonlinear learned local features. It uses independence of the observed views, not independence of the labels being copied across sites. This is the 2-orthogonality condition of {[}1{]} on these basis tensors.

Let \(B=\sum_r A_r\) be the nominal prediction. Conditional on the training data and the choice of products,

\[
 \mathbb E_{\rm test,gains}(\widehat F-F_\theta)^2
 =\|B-F_\theta\|_2^2+v_0\sum_r\|A_r\|_2^2
 \ \ge\ \sum_s(B_s-\theta_s t_s)^2+
 \frac{v_0}{R}\left(\sum_s|B_s|\right)^2 .
 \tag{3}
\]

This uses the conditional moments to eliminate cross covariances of gain errors. It holds for any subset of coordinates on the right after discarding terms. Unconditional decorrelation is insufficient. With independent fair signs \(U,X\) the gains \(1+U,1+UX\) are unconditionally independent, yet the gain errors on the two terms \(1,X\) are identical. If the conditional covariance is bounded above and below by fixed positive multiples of the identity, the proof of (1) and the exponents in (7) still go through with the smaller constant in the converse and the larger one in the construction. Exact equality results below use the stated scalar covariance.

\subsection{Two converses}\label{two-converses}

For any real \(b\), restricting (3) to \(I_n>b\) gives

\[
 L_n(m,R)\ \ge\ \Pr(I_n>b)-R\,2^{-b}/v_0.
 \tag{4}
\]

Indeed \(t_s\le 2^{-b/2}\) there. Minimize \(-2\cdot 2^{-b/2}u+v_0 u^2/R\) over \(u\ge0\). This bound holds even given the signs.

For the sample converse, put an independent uniform prior on the signs. Supply the learner with all other signs when estimating a particular coefficient. After subtracting the known contribution and multiplying each label residual by \(\phi_s(X)\), the experiment consists of \(m\) iid \(N(\theta_s t_s,\sigma^2)\) observations. The posterior sign mean has distribution \(\tanh(u_s\theta_s+\sqrt{u_s}Z)\) where \(u_s=m p_s/\sigma^2\) and \(Z\) is standard normal. Here and below \(p_s\) denotes the full string mass when working at length \(n\). By \(|\tanh x|\le|x|\), squared posterior mean in expectation is at most \(\min(1,u_s+u_s^2)\). Additional information can only lower the mean squared prediction error. Bessel's inequality, summation and the Bayes lower bound give

\[
 L_n(m,R)\ \ge\ \sum_s p_s(1-u_s-u_s^2)_+ .
 \tag{5}
\]

A separate genie per coordinate is legitimate because this is a sum of squared errors. It does not assert that one learner receives all these genies.

For any interval of length one, Berry--Esseen bounds the probability that \(I_n\) lies in it by \(C_0/\sqrt n\), uniformly in its location. This includes lattice distributions. On \(I_n>b=\log m\), the deficiency in (5) relative to the full tail is bounded by a geometric sum over successive unit intervals, hence by \(O_\sigma(n^{-1/2})\). At \(b=\log R+\frac12\log n\) the error term in (4) is \(1/(v_0\sqrt n)\). Choose the converse corresponding to the smaller threshold. This proves the lower half of (1).

\subsection{A joint construction}\label{a-joint-construction}

Keep \(J=\{s:-\log p_s\le b\}\). The same interval bound, summed backwards, gives

\[
 N=|J|=\mathbb E[2^{I_n}\mathbf1\{I_n\le b\}]
 \le C_1 2^b/\sqrt n,\qquad
 A=\sum_{s\in J}t_s
 \le C_2 2^{b/2}/\sqrt n .
\]

Form the empirical average of \(\phi_s(X)Y\) over the training examples for each \(s\in J\), clipped to \([-t_s,t_s]\). The resulting \(\widehat c_s\) has mean squared error at most \((1+\sigma^2)/m\) because \(\phi_s^2=1\) and clipping cannot increase that error.

If \(A=0\) return zero. Otherwise draw \(R\) independent indices from \(J\) with probabilities \(q_s=t_s/A\). Use the sampled products with coefficients \(\widehat c_s/(R q_s)\) and independent gains. Conditional on the training data, their mean is the clipped approximation. The sum of integrated variances is at most \((1+v_0)\sum_s\widehat c_s^2/(R q_s)\le(1+v_0)A^2/R\). Thus

\[
 L_n(m,R)\le
 \Pr(I_n>b)+N(1+\sigma^2)/m+(1+v_0)A^2/R .
 \tag{6}
\]

Both charges are \(O(n^{-1/2})\) at the smaller of the two budgets. No training-word oracle or accurate sign recovery on the entire kept set is needed. A deterministic version uses \(\lfloor R t_s/A\rfloor\) replicas and omits zero counts. The omitted mass is at most \(A^2/R\) and the added variance at most \(2v_0A^2/R\). This proves Theorem 1. \(\square\)

\subsection{Interpretation and scope}\label{interpretation-and-scope}

The count \(N\) prices errors from estimating coefficients. The squared sum \(A^2\) prices redistribution of product precision. In the central window \(b=nH+O(\sqrt n)\), \(N\) scales as \(2^b/\sqrt n\) (outside it we only need the uniform upper bound) while \(A^2\) costs only \(O(2^b/n)\). This difference produces the half-logarithm. In the uniform case \(V=0\) the concentration step fails. Equations (3), (5) and (6) instead give \(\Theta(|\mathcal S|^n)\) for both budgets at fixed nontrivial risk.

The theorem is an information-theoretic comparison with fully specified feature indices and masses. It makes no claim of recovering the incidence pattern. A learner computing all moments by brute force uses time proportional to \(mN\) times the per-feature evaluation cost. Importantly, one label is one scalar. Giving all matrix outputs per example changes the observation problem.

\section{Both sides of the transition}\label{both-sides-of-the-transition}

For a law \(q\) on the finite support of \(p\), put \(h(q)=H(q)\), \(d(q)=D(q\Vert p)\) and \(c(q)=h(q)+d(q)=-\sum_i q_i\log p_i\). Let \(m=\lceil2^{ns}\rceil\), \(R=\lceil2^{nr}\rceil\), \(r,s\ge0\). Define the minimum over an empty set to be \(+\infty\).

\noindent\textbf{Theorem 3.} With fixed positive noise levels, the limiting exponents are

\[
\begin{aligned}
 \lim_n-\frac1n\log(1-L_n(m,R))
 &=\min_q\{d(q)+(h(q)-r)_++(c(q)-s)_+\},\\
 \lim_n-\frac1n\log L_n(m,R)
 &=\min\left\{\min_q[d(q)+(r-h(q))_+],\
                \min_{q:c(q)\ge s}d(q)\right\}.
\end{aligned}
\tag{7}
\]

The first line prices the small fraction explained below the transition. The second prices the remaining error above it. Both charges affect the \emph{same} type in the first line. Optimizing the sample and product rates separately there could select incompatible parts of the spectrum.

\emph{Proof.} A type class \(Q\) has \(M\) assignments of mass \(w=2^{-nc(q)}\) each, total \(P=Mw\). All factors omitted in the standard estimates \(M=2^{nh(q)+O(\log n)}\) and \(P=2^{-nd(q)+O(\log n)}\) are polynomial uniformly in the type. There are at most polynomially many classes.

\textbf{Small explained fraction, converse.} Again use a uniform prior on the signs, and write \(\mu_i\) for the posterior mean sign given the training data. Conditional on this data, the possible improvement over zero on class \(Q\) is at most \[
 \min\left(\sum_{i\in Q}w\mu_i^2,\
       \frac R{v_0}w\max_{i\in Q}\mu_i^2\right).
\] The first bound discards the noise charge. The second discards the squared nominal predictor and uses (3) with duality between \(\ell_1\) and \(\ell_\infty\). This applies simultaneously across classes since the square of the sum of their nonnegative \(\ell_1\) lengths dominates the sum of squares.

The genie posterior means \(\mu_i^*\) satisfy \(\mu_i=\mathbb E[\mu_i^*\mid\text{data}]\) in the common prior experiment. Jensen bounds the expectation of their maximal squared magnitude by that of the genie maximum. For \(u=mw/\sigma^2\le1\) this last expectation is at most \(2u^2+2u\mathbb E\max_i Z_i^2=O(u\log(2M))\), by the union bound on standard Gaussian tails. The \(Z_i\) need not be independent. For \(u>1\) use one. Consequently the gain is bounded above, up to polynomial factors, by the largest \[
 P\min(1,mw)\min(1,R/M).
 \tag{8}
\]

\textbf{Small explained fraction, construction.} Choose the maximizing class, and use one gate on each of \(\min(R,M)\) assignments. For these assignments multiply each empirical feature-label average by \[
 \frac{u'}{1+v_0},\qquad
 u'=\frac{w}{w+(1+\sigma^2-w)/m}.
\] The empirical mean has expectation \(\theta_i\sqrt w\) and second moment \(w/u'\). Each product thus explains \(w u'/(1+v_0)\) in expectation for every sign choice. The total \(\min(M,R)w u^\prime/(1+v_0)\) is at least a constant multiple of the corresponding term in (8). Taking exponents gives the first line of (7).

\textbf{Small remaining error, converse.} On any single class, (3) and Cauchy--Schwarz give risk at least \(P v_0 M/(R+v_0 M)\). On any class with \(mw\) bounded above by a constant, the genie for (5) leaves a strictly positive posterior sign variance in expectation, by the Gaussian two-point experiment and continuity on bounded \(u\). This costs a constant multiple of \(P\). For any \(q\) with \(c(q)\ge s\), take types within \(O(1/n)\) of \(q\). The linearity of \(c\) gives \(mw=O(1)\) even at equality, so this argument includes the boundary.

\textbf{Small remaining error, construction.} When \(r=0\) the proposed exponent is zero and the converse already suffices. Otherwise allocate at least \(\lfloor R/K\rfloor\) products to every class, where \(K\) is the number of types. Give every member equal whole repetitions and neglect the class when that count is zero. With known signs the error per class is at most a polynomial times \(P\min(1,M/R)\).

Fix any \(\delta>0\). On classes with \(c(q)>s-\delta\) return zero. On the rest use median-of-means to recover each sign. For example, a group of \(\lceil 16(1+\sigma^2)/w\rceil\) samples gives sign error at most \(1/16\) by Chebyshev. A majority over independent groups has sign error \(\exp[-\Omega(mw)]\), uniformly doubly exponentially small on the retained classes. The expected squared error due to wrong signs within each such class is at most \(4P\max_i\Pr(\text{wrong sign at }i)\) and hence negligible, and their product-noise variance is unchanged. The discarded classes cost at most a polynomial times \(2^{-n\min_{q:c(q)\ge s-\delta}d(q)}\). Take \(n\) to infinity, then \(\delta\) down to zero, and use compactness and continuity. Standard type approximation also justifies minimizing over arbitrary \(q\) rather than rational types in the unconstrained minima. \(\square\)

\subsection{What survives a change of learning model?}\label{what-survives-a-change-of-learning-model}

A useful comparison is the skill model of Nam et al.~{[}11, Eq. (12) and Appendix C.2{]}. Each example there identifies one skill. The learner has the most frequent \(R\) skills available, with disjoint supports. In the infinite training time limit, followed by a vanishing positive initial strength, the normalized loss equals the mass of unavailable or unobserved skills. The authors study power-law frequencies. The following comparison substitutes an arbitrary product frequency list and derives its implications.

Sort the probabilities \(w_i\) of \(p^n\) in decreasing order. For a dictionary with one noiseless observation sufficient for each skill, normalized expected loss is \[
 L_{\rm dict}=\sum_{i>R}w_i+\sum_{i\le R}w_i(1-w_i)^m .
\] Sums stop at the support size. This model agrees with (1) to its stated accuracy. Indeed, reduce \(b\) in (1) by a fixed constant \(C\) so that the count bound in Section 2 puts all entries above \(2^{C-b}\) inside the dictionary. The loss from this change in threshold is \(O(1/\sqrt n)\) by interval concentration. Each included weight costs at most \(1/(em)\) in missing mass. The count bound and \(2^b\le m\) control their total. Conversely, above information \(b\) the learned mass is at most \(R2^{-b}\) if capacity binds. If examples bind it is at most \(m\sum_{w_i<1/m}w_i^2\), again \(O(1/\sqrt n)\) by summing unit information strips.

The first line of (7) agrees as well. The explained mass is the sum of the largest \(R\) values of \(w_i[1-(1-w_i)^m]\), each comparable to \(w_i\min(1,mw_i)\). One class contributes at most (8). Using any one class alone gives a lower bound within a constant of that class's term. There are polynomially many classes. The gate term of the second line of (7) also occurs as a random-coding bound in lossless coding {[}12, Corollary 2{]}.

\textbf{A separation at high reliability.} Let \(r\ge\log|\mathcal S|\) and \(s>\max_i(-\log p_i)\). The dictionary loss is at most \(\exp(-2^{n(s-\max_i(-\log p_i))})\). In contrast, (7) gives a finite error exponent for any finite \(r\) in the noisy product model. One can already see this on a uniform alphabet of size \(K\ge2\) with \(R=K^n\) and \(m=K^{2n}\). The dictionary's error is at most \(\exp(-K^n)\). Even knowing every sign leaves normalized product error at least \(v_0/(1+v_0)\) by (3). This last example has \(V=0\) and uses no normal approximation.

Thus the central transition alone cannot distinguish a learner recording isolated, directly observed skills from an optimal predictor of overlapping noisy features. Reliability at large budgets can distinguish them. Our claim is the matching minimax characterization under the observation and execution constraints, with no priority claim for the form of the central threshold or the exponent expressions in isolation.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{reliability.pdf}
\caption{Two regimes of the comparison with the skill model of Nam et al.~[11]. Left, the leading tail in (1) for $p=(.7,.3)$, $n=256$. The bottleneck changes at the solid line, four bits below equal counts (dotted). Right, $p=(.5,.5)$, $R=2^n$, $m=4^n$ and $v_0=1$. Here $L$ is $(1-2^{-n})^{4^n}$ for the dictionary and exactly $1/2$ under noisy products with the teacher revealed, by common shrinkage. These are analytic curves.}
\end{figure}

\section{Known targets at finite width}\label{known-targets-at-finite-width}

The next result applies more generally than Theorem 1. Suppose each input is independent and has a finite orthonormal family of features. A target in the product span has a coefficient tensor \(T\) with an additional Euclidean factor for a vector output. Normalize \(\|T\|_F=1\). Linear readout of noisy scalar products allows any real vector of weights per product. Let \(\nu\) denote the real projective tensor norm, the infimum of the sum of norms of rank-one terms representing the tensor. Define \[
 S_\epsilon(T)=
 \inf_{\|T-B\|_F^2<\epsilon}
 \frac{\nu(B)^2}{\epsilon-\|T-B\|_F^2}.
\] Let \(R_*(\epsilon)\) be the minimum number of noisy product terms needed for risk at most \(\epsilon\) when \(T\) is known, \(0<\epsilon<1\).

\noindent\textbf{Theorem 4.} For any such tensor, \[
 v_0 S_\epsilon(T)\le R_*(\epsilon)
 \le\left\lceil(1+v_0)S_\epsilon(T)\right\rceil .
 \tag{9}
\]

\emph{Proof.} Project each site's local function onto its designated feature subspace. Independence turns this into the orthogonal projection of the product. It preserves separability, cannot increase the approximation error and cannot increase its gain-noise cost. If the projected nominal tensor is \(B\) and its terms \(A_r\), then \(\sum_r\|A_r\|_F^2\ge\nu(B)^2/R\). Randomized strategies for a known target cannot improve the best deterministic choice. For the upper bound sample \(R\) atoms from a minimum-norm decomposition with probabilities proportional to their norms, rescaling each to norm \(\nu(B)/R\). The sum of these rescaled, gain-perturbed atoms has expectation \(B\) and variance \[
 \big((1+v_0)\nu(B)^2-\|B\|_F^2\big)/R.
\] Some choice of atoms therefore meets the bound after averaging over gains alone. A norm-minimizing decomposition exists by compactness of the convex hull of unit pure tensors. The infimum in \(S_\epsilon\) is attained, since \(\nu(B)\ge\|B\|_F\ge1-\sqrt\epsilon\) on the feasible set and the ratio diverges at its boundary. \(\square\)

\subsection{A closed form on shared-index tensors}\label{a-closed-form-on-shared-index-tensors}

Allow an output site as one of the sites carrying shared variables. Its basis vectors take the place of the corresponding features. Equation (2) still holds, now with that site's vector norm as one of the factors. Orthogonal projection onto the support of \(T\) does not increase \(\nu\), since (2) bounds the \(\ell_1\) sum of projected coordinates of any unit atom by one. On the support, \(\nu\) equals the sum of absolute coordinates by the reverse coordinate decomposition. This argument extends verbatim to orthonormal rank-one coordinates meeting (2), including Derksen's 2-orthogonal families {[}1{]}.

\noindent\textbf{Corollary 5.} Write the nonzero magnitudes as \(t_i>0\), \(\sum t_i^2=1\). There is a unique \(0<\lambda<\max t_i\) satisfying \[
 \sum_i\min(t_i^2,\lambda t_i)=\epsilon .
\] Then \[
 S_\epsilon(T)=\sum_i(t_i/\lambda-1)_+.
 \tag{10}
\]

\emph{Proof.} Choose the target signs and optimize over nonnegative coefficients \(x\). Set \(y_i=(t_i-\lambda)_+\) and \(G=\sum y_i>0\). The left side of the defining equation is continuous and strictly increasing to one on the indicated interval. The unique minimizer of \(\sum(t_i-x_i)^2+(\lambda/G)(\sum x_i)^2\) is \(y\) by the one-sided derivatives at zero and strict convexity. The minimum equals \(\epsilon\) by substitution. Rearranging bounds the ratio below by \(G/\lambda\), attained at \(y\). \(\square\)

This finite quantity can differ greatly from the number of coefficients covering mass \(1-\epsilon\). Give one coefficient squared mass \(1/2\) and \(M\) others mass \(1/(2M)\) each. At \(\epsilon=1/2\) the covering count is one, yet (10) gives \(2\sqrt M\). Even tiny fluctuations in the retained contribution consume error that must then be recovered from many small coefficients.

\subsection{What changes for matrix products?}\label{what-changes-for-matrix-products}

Let \(X\) have dimensions \(a\times d\), \(Y\) dimensions \(b\times d\), with independent matrices and centered, orthonormal entries within each matrix. Thus \(\mathbb E X_{ik}X_{i^\prime k^\prime}=\delta_{ii^\prime}\delta_{kk^\prime}\) and likewise for \(Y\). Let \(E\) be any fixed nonempty bipartite mask on row pairs. Predict \((X Y^\top)_{ij}\) for \((i,j)\in E\), normalizing squared Frobenius loss by \(P=|E|d\). Write \(L_R\) for the optimal normalized known-target risk with \(R\ge 1\) products. If one output is selected uniformly and independently after preprocessing, from the same gate bank, its squared error divided by \(d\) has this same risk in expectation. This uses one common readout bank and prohibits uncharged recomputation of inputs after selection.

The coefficient magnitudes of the normalized map are \(P^{-1/2}\). For any \(R\), \[
 L_R\ \ge\ \frac{v_0P}{R+v_0P}.
 \tag{11}
\] This follows from (3) or (10). If nominal exactness is imposed the stronger \(v_0P/R\) follows immediately. Repetition of ordinary products attains (11) at multiples of \(P\) with an optimal common shrinkage. For \(R=o(P)\), fixed nonzero gain noise forces the optimal risk to tend to one even with arbitrary nonlinear encoders of each entire matrix. One may include \(R_0\) shared terms and \(k\) fresh terms per queried pair by using \(R=R_0+|E|k\), provided their features and linear readouts are fixed independently of the test input and gains, and fresh terms depend only on their pair and their separate input. Coupling the separate queries with independent fresh noises produces the common bank. The orthonormality hypothesis matters. If \(X_{ik}=U_i\) for each \(k\), with \(U_i\) independent fair signs, and \(Y\) has iid fair signs, the scores still have energy \(d\) each. One product per edge computes \(U_i\sum_kY_{jk}\) before noise. With shrinkage the relative error is \(v_0/(1+v_0)\), below (11) for \(d>1\).

The same statement when rows are correlated need not scale as \(|E|d\). For example, if all rows within each table coincide, all output entries are identical, requiring only one dot product. More generally, for a full mask and \(X=A U B^\top,\;Y=C W D^\top\) with independent standardized \(U,W\), an orthogonal change of row and hidden coordinates gives coefficients proportional to \(\alpha_i\beta_h\gamma_j\), the singular values of \(A,B^\top D,C\) respectively. Indeed take their three SVDs, move left and right orthogonal maps to the two inputs and output, and use orthonormality of transformed entries in \(L^2\). Normalize by the product of their Frobenius norms, assumed nonzero. Now (10) applies. An arbitrary sparse mask need not commute with the row transformations.

\subsection{Exact equality depends on which scores are requested}\label{exact-equality-depends-on-which-scores-are-requested}

\noindent\textbf{Theorem 6.} Equality in (11) holds if and only if there is a unit-norm tight frame of \(R\) vectors in \(\mathbb R^{E\times[d]}\), each of the form \[
 g=(u_i h_k w_j)_{(i,j)\in E,\,k\le d},\qquad
 \operatorname{supp}(u)\times\operatorname{supp}(w)\subseteq E,
 \qquad \|u\|=\|h\|=\|w\|=1.
\] Here the frame equation is \(\sum_r g_r g_r^\top=(R/P)I_P\). In particular \(R\ge P\). A full rectangle attains equality at every \(R\ge P\). At \(R=P+1\) and \(d\ge2\), a mask without four-cycles attains equality precisely when all nonisolated vertices form a single star.

\emph{Proof.} Minimize the strictly convex lower expression from (3) on the target coordinates. It has the unique minimizer equal to the target scaled by \(\gamma=R/(R+v_0P)\). At equality the nominal predictor must equal that scaled target everywhere, the product terms must have equal norm and each must saturate the correlation inequality. In detail, the unnormalized target paired with a unit atom with matrices \(A,B\) and output \(C\) of unit Frobenius norm gives \[
 \langle C,AB^\top\rangle
 \le \|AB^\top\|_F\le\|A\|_F\|B\|_F=1,
\] where \(C\) is zero outside \(E\). The sum of the correlations equals the sum of the atom norms at equality. Thus after signs are absorbed every atom must give equality. The last inequality follows from the operator norm of \(B\), bounded by its Frobenius norm. Equality requires \(B=w h^\top\), \(A=u h^\top\), \(C=u w^\top\) and the specified rectangle support. Projecting onto the original features cannot lose any product energy at equality.

For indices \((i,k),(j,l),(i',j')\) of an atom's three factors the entry becomes \(u_i h_k w_j h_l u_{i'} w_{j'}\). Regrouping into rows \((i,k,j)\) and columns \((i',l,j')\) gives \(gg^\top\). Entries outside the mask in either grouped index vanish. The original target becomes the identity on the \(P\) coordinates. Equal atom norms therefore give exactly the displayed frame. Conversely use the frame atoms, scale each by \(\gamma P/R\) in the unnormalized calculation, and obtain the equality risk. The infimum for fixed \(R\) is attained because a bounded risk bounds the individual atom norms, and the rank-at-most-one set is closed in finite dimensions.

\textbf{Full rectangle.} For a dimension \(k\), let \(H_k(t)\) have the complex entries \(k^{-1/2}\exp(2\pi i\ell t)\) at frequencies \(\ell=-(k-1)/2,\ldots,(k-1)/2\) in steps of one. The opposite-frequency pairs are transformed unitarily to real cosine and sine coordinates. Each resulting vector has norm one. Use the three real vectors corresponding to \(H_a(t),H_d(at),H_b(adt)\) at \(t=0,1/R,\ldots,(R-1)/R\). Before the three changes of basis the product frequencies are exactly \(P\) consecutive values, possibly half-integers, by mixed-radix expansion. Pairwise differences are nonzero integers of magnitude below \(R\). The finite Fourier sum gives the frame equation. The unitary changes preserve it and make the frame real.

\textbf{No four-cycles.} For \(R=P+1\) a unit tight frame has no orthogonal pair. Indeed its scaled Gram matrix is a rank-\(P\) orthogonal projection with constant diagonal \(P/R\), so the complementary rank-one projection has all entries of modulus \(1/R\). In a mask without four-cycles an allowed rectangle must be a star. Assign each frame vector to one of its star centers, breaking singleton ties arbitrarily. Two distinct centers on the same side would have disjoint supports, impossible. All edges occur by the frame equation. Hence either one center covers all edges or there are two opposite centers joined by a central edge. In the nonstar case let the two centers have \(a'\) and \(b'\) additional edges, both positive.

Every vector at either center must use the central edge, since it has nonzero inner product with every vector at the other center. Restrict the analysis matrix, whose rows are the frame vectors, to the first center's rows. The \(a'd\) columns on its leaf edges are independent and orthogonal to the \(d\) columns on the central edge, since all those leaf columns vanish at the other center. The central columns also have rank \(d\). In fact the direction vectors \(h\) on any one leaf must span \(\mathbb R^d\), and every such row has a nonzero multiple of the same \(h\) on the central edge. The first center therefore needs at least \((a'+1)d\) rows. Similarly the other needs \((b'+1)d\). Together they need \(P+d>P+1\). Stars are full rectangles. \(\square\)

For \(d=1\) the last conclusion changes. A double star with \(a'\) and \(b'\) leaf edges admits equality. In each group of \(t+1\) rows, \(t=a'\) or \(b'\), use the \(t\) columns of an orthonormal basis perpendicular to the constant vector, scaled by \(\sqrt{(P+1)/P}\) on the leaf columns. On the common edge use a constant column of squared norm \(1-t/P\) in that group. Rows have norm one and all columns are orthogonal with the required total squared norm. These are star-supported products. This small exception helps test the role of separability in the shared hidden index.

\section{Computational tests}\label{computational-tests}

All results in this section are CPU calculations in the accompanying folder. The experiment plan appears in design.md. No claim about learned language models follows from these tests.

\subsection{One noisy label per example}\label{one-noisy-label-per-example}

We used the triangle in Section 1 with side eight, giving 512 coefficients. The nine index bits have independent mass \(.2\) for a one, so the squared magnitudes are substantially nonuniform. At each of 32 seeds we resampled the unknown signs, inputs and labels with \(\sigma=1\). The sample sizes were nested within a seed. At inference each product receives independent inverted dropout at keep probability \(1/2\), so \(v_0=1\).

The moment learner uses empirical coefficient averages \(a_i\), with \[
 u_i=\frac{p_i}{p_i+(1+\sigma^2-p_i)/m}.
\] If coordinate \(i\) has \(k_i\) gates, give every copy coefficient \(u_i a_i/(k_i+v_0)\). In expectation over training and testing this explains \(p_i u_i k_i/(k_i+v_0)\) per coordinate, by the second moment used in (8). Consequently the best counts \textbf{within this estimator with a data-independent schedule} assign the next gate to the largest marginal gain \[
 \frac{p_i u_i v_0}{(k_i+v_0)(k_i+1+v_0)} .
\] The sequences decrease, so taking the largest available gain selects the largest feasible set of increments. This calculation does not establish global optimality over all encoders. It also gives an exact expectation for each schedule, independently of the random trials.

The table reports mean conditional population squared errors. Index order cycles through the raw list. Probability order cycles from highest mass down. The oracle uses the true signs and optimizes its own replication schedule. The unlimited moment learner uses all coordinates with no gain noise. Zero prediction has risk one.

\begin{center}\small\setlength{\tabcolsep}{4.2pt}\begin{tabular}{@{}lrrrrrr@{}}\toprule
Examples & Products & Index & Probability & Greedy & Oracle & Unlimited learner\\\midrule
16 & 16 & .946 & .929 & .906 & .725 & .843\\
128 & 128 & .828 & .778 & .653 & .424 & .554\\
1,024 & 128 & .732 & .626 & .482 & .424 & .235\\
8,192 & 1,024 & .375 & .375 & .169 & .134 & .063\\
\bottomrule\end{tabular}\end{center}

At 1,024 examples and 128 products the greedy method used only 46 distinct coefficients. The across-seed standard deviation was .0118, and its exact expectation .4771. The distinct-coefficient comparison therefore matters. At 8,192 examples and twice as many products as coefficients, the greedy solution used only 256 of 512 terms. Even then the unlimited moment learner performed much better. All 12 resource pairs, negative controls and analytic means are in summary.csv.

The main script evaluates conditional population expectations by orthogonality. For one middle budget we also generated 2,048 fresh test triples and dropout draws per seed. The mean literal-minus-predicted difference was \(+.00535\) with an across-seed standard error \(.00221\). Because that discrepancy was 2.43 standard errors we ran a separately identified follow-up on 32 new seeds with 16,384 test triples each. The difference was \(-.00090\) with standard error \(.00092\). Both original and follow-up measurements are retained.

\subsection{Extrapolation checks without generating the tensor}\label{extrapolation-checks-without-generating-the-tensor}

For \(p=(.8,.2)\), \(\epsilon=.30\) and both variances one, binomial type sums evaluate (4)--(6), (9)--(10) at very large \(n\). Figure 1 and the table show a lower and a constructive upper bound on joint error near \(m=2^{z_n}\) and \(R=2^{z_n}/\sqrt n\). We used ceiling for small budgets and log arithmetic for the large ones. The lower bound is the maximum of the genie and known-target convex bounds. For the upper bound the moment estimator on an information prefix has exact estimation error per coefficient \(p_i(1-u_i)\) and expected square \(p_i u_i\le p_i\). The sampling argument for (6) therefore still applies with that sharper error sum. We take the least of these upper bounds on a specified grid of prefixes. The table is numerical, subject to floating-point error, with no interval certification.

\begin{center}\small\setlength{\tabcolsep}{8pt}\begin{tabular}{@{}lrrr@{}}\toprule
$n$ & Lower & Information tail & Upper\\\midrule
16 & .486 & .202 & .710\\
256 & .363 & .299 & .424\\
4,096 & .315 & .301 & .329\\
65,536 & .304 & .301 & .307\\
\bottomrule\end{tabular}\end{center}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.75cm,y=4.6cm,font=\footnotesize]
\foreach \t in {0.2,0.3,0.4,0.5,0.6,0.7,0.8}{
 \draw[graytext!22] (2,\t)--(16,\t);
 \node[left,graytext] at (2,\t){\t};}
\foreach \i/\l in {2/4,4/16,6/64,8/256,10/{1,024},12/{4,096},14/{16,384},16/{65,536}}{\node[below] at (\i,.15){\l};}
\node at (9,-.04){Number of copies $n$ (log scale)};
\node[rotate=90] at (.6,.48){Normalized squared error};
\draw[navy,thick] (2,.925)--(2.9,.925) node[right,black]{Lower bound};
\draw[pine,thick] (7.0,.925)--(7.9,.925) node[right,black]{Construction};
\draw[clay,dashed,thick] (12,.925)--(12.9,.925) node[right,black]{Tail};
\fill[pine!8] (2,0.48800) -- (3,0.49771) -- (4,0.48573) -- (5,0.45550) -- (6,0.42002) -- (7,0.38904) -- (8,0.36247) -- (9,0.34378) -- (10,0.33019) -- (11,0.32112) -- (12,0.31468) -- (13,0.31019) -- (14,0.30720) -- (15,0.30504) -- (16,0.30358) -- (16,0.30685) -- (15,0.30996) -- (14,0.31398) -- (13,0.32115) -- (12,0.32858) -- (11,0.34078) -- (10,0.36043) -- (9,0.38443) -- (8,0.42351) -- (7,0.46832) -- (6,0.54524) -- (5,0.61207) -- (4,0.70958) -- (3,0.78782) -- (2,0.79636) -- cycle;
\draw[thick,navy] (2,0.48800) -- (3,0.49771) -- (4,0.48573) -- (5,0.45550) -- (6,0.42002) -- (7,0.38904) -- (8,0.36247) -- (9,0.34378) -- (10,0.33019) -- (11,0.32112) -- (12,0.31468) -- (13,0.31019) -- (14,0.30720) -- (15,0.30504) -- (16,0.30358);
\fill[navy] (2,0.48800) circle (1.25pt);
\fill[navy] (3,0.49771) circle (1.25pt);
\fill[navy] (4,0.48573) circle (1.25pt);
\fill[navy] (5,0.45550) circle (1.25pt);
\fill[navy] (6,0.42002) circle (1.25pt);
\fill[navy] (7,0.38904) circle (1.25pt);
\fill[navy] (8,0.36247) circle (1.25pt);
\fill[navy] (9,0.34378) circle (1.25pt);
\fill[navy] (10,0.33019) circle (1.25pt);
\fill[navy] (11,0.32112) circle (1.25pt);
\fill[navy] (12,0.31468) circle (1.25pt);
\fill[navy] (13,0.31019) circle (1.25pt);
\fill[navy] (14,0.30720) circle (1.25pt);
\fill[navy] (15,0.30504) circle (1.25pt);
\fill[navy] (16,0.30358) circle (1.25pt);
\draw[thick,pine] (2,0.79636) -- (3,0.78782) -- (4,0.70958) -- (5,0.61207) -- (6,0.54524) -- (7,0.46832) -- (8,0.42351) -- (9,0.38443) -- (10,0.36043) -- (11,0.34078) -- (12,0.32858) -- (13,0.32115) -- (14,0.31398) -- (15,0.30996) -- (16,0.30685);
\fill[pine] (2,0.79636) circle (1.25pt);
\fill[pine] (3,0.78782) circle (1.25pt);
\fill[pine] (4,0.70958) circle (1.25pt);
\fill[pine] (5,0.61207) circle (1.25pt);
\fill[pine] (6,0.54524) circle (1.25pt);
\fill[pine] (7,0.46832) circle (1.25pt);
\fill[pine] (8,0.42351) circle (1.25pt);
\fill[pine] (9,0.38443) circle (1.25pt);
\fill[pine] (10,0.36043) circle (1.25pt);
\fill[pine] (11,0.34078) circle (1.25pt);
\fill[pine] (12,0.32858) circle (1.25pt);
\fill[pine] (13,0.32115) circle (1.25pt);
\fill[pine] (14,0.31398) circle (1.25pt);
\fill[pine] (15,0.30996) circle (1.25pt);
\fill[pine] (16,0.30685) circle (1.25pt);
\draw[thick,clay,dashed] (2,0.18080) -- (3,0.20308) -- (4,0.20175) -- (5,0.30176) -- (6,0.29002) -- (7,0.33076) -- (8,0.29911) -- (9,0.28402) -- (10,0.29838) -- (11,0.29090) -- (12,0.30071) -- (13,0.29821) -- (14,0.30052) -- (15,0.29999) -- (16,0.30111);
\fill[clay] (2,0.18080) circle (1.25pt);
\fill[clay] (3,0.20308) circle (1.25pt);
\fill[clay] (4,0.20175) circle (1.25pt);
\fill[clay] (5,0.30176) circle (1.25pt);
\fill[clay] (6,0.29002) circle (1.25pt);
\fill[clay] (7,0.33076) circle (1.25pt);
\fill[clay] (8,0.29911) circle (1.25pt);
\fill[clay] (9,0.28402) circle (1.25pt);
\fill[clay] (10,0.29838) circle (1.25pt);
\fill[clay] (11,0.29090) circle (1.25pt);
\fill[clay] (12,0.30071) circle (1.25pt);
\fill[clay] (13,0.29821) circle (1.25pt);
\fill[clay] (14,0.30052) circle (1.25pt);
\fill[clay] (15,0.29999) circle (1.25pt);
\fill[clay] (16,0.30111) circle (1.25pt);
\end{tikzpicture}
\caption{Joint error near the two predicted budgets for the binary law $(.8,.2)$, with target error $.30$. Shading spans the computed lower and upper bounds. At short lengths the information tail lies outside that range. Its discrepancy vanishes in the limit.}\label{fig:curves}
\end{figure}

The tail approximates a limit and can lie outside the finite bounds. At \(n=65{,}536\), the sample-only log-budget bounds differ from \(z_n\) by approximately \(-2.05\) and \(+.86\) bits. The known-target log-gate bounds differ from \(z_n-\frac12\log n\) by approximately \(+2.09\) and \(+3.09\) bits, before integer ceiling. These distinct offsets explain why the asymptotic half-logarithm need not be obvious at small dimensions. See spectrum.csv.

\subsection{Control computations}\label{control-computations}

frames.py verifies 256 rectangular designs with each dimension from one through four and \(R-P\) equal to zero, one, two or seven. The largest absolute entrywise deviation from the frame equation was \(5.7\times10^{-15}\) rounded upward. Direct tensor reconstruction and the normalized risk check passed. The script also checks 25 scalar double stars and seven simplex nonorthogonality cases. It verifies the counterexample after (10) through \(M=4096\). These computations illustrate the constructions. The general nonexistence claim relies on the proof.

The ordinary Strassen seven-product expression for two-by-two multiplication gives total coefficient energy 32 on a target of squared norm eight. Exact enumeration of the 128 dropout patterns at \(v_0=1\) gives unshrunk relative error four. Schoolbook gives one at eight terms. This is the original Strassen expression. Xie et al.~{[}5{]} improve its coefficient energy to \(200/9\) and certify that optimum for exact real seven-term expressions. For \(P=8\), \(R=7\) and \(v_0=1\), (11) allows bias and gives \(8/15\). The separate bound under nominal exactness is \(8/7\), weaker than the \(25/9\) given by the sharp seven-term result.

\section{Precision thresholds for recursive matrix products}\label{precision}
\subsection{An unrestricted lower bound and a restricted construction}
\noindent\textbf{Theorem 7 (variance required for subcubic width).}
Normalize the matrix-product tensor of side \(d\) to Frobenius norm one. Its independent product gains have conditional covariance \(vI\) and conditional mean one. Equation (11) gives \[
 L_R\ge vd^3/(R+vd^3).
\] A subcubic width \(R\le C d^\alpha\) with MSE at most \(\epsilon\in(0,1)\) therefore requires \(v\le C\epsilon d^{-(3-\alpha)}/(1-\epsilon)\). Under a \textbf{postulated} \(v\asymp2^{-2k}\), this yields \(k\ge(3-\alpha)\log_2 d/2-O_{\epsilon,C}(1)\). It is necessary. The formula contains no matching construction for arbitrary algorithms. At fixed \(v>0\) width \(\Theta_{v,\epsilon}(d^3)\) follows since repeating schoolbook terms a constant number of times suffices.

\href{https://arxiv.org/pdf/2609.26077}{Xie et al.} prove the minimum energy \(200/9\) for exact seven-term real \(2\times2\) decompositions. Dividing by eight gives \(25/9\). For a balanced decomposition tensorized \(q\) times with one gain on each final product and side \(d=2^q\), the exact unshrunk risk is \(v(25/9)^q\). With \textbf{one common multiplier} \(c\), the risk is \((1-c)^2+v c^2(25/9)^q\), minimized at \(c=1/(1+v(25/9)^q)\). This gives a critical block and a hybrid exponent for that implementation. Take the largest dyadic \(B\le d\) satisfying \[
 vB^{\log_2(25/9)}\le \epsilon/(1-\epsilon).
\] If \(v\) is too large even at \(B=1\), replicate the schoolbook terms. Otherwise take a schoolbook outer product and balanced \(B\)-block inner product. Equal common shrinkage and multiplication of coefficient energies give the same risk independent of the outer side. Width is \(d^3 B^{-\log_2(8/7)}\). For other dimensions pad to a multiple \(D\) of \(B\) with \(D<d+B\); the discarded terms can only reduce absolute error, but normalizing by \(d^3\) costs a factor \((D/d)^3\). Budget slack or separate boundary blocks suffice. A fused end-product noise law does not cover independent rounding at all recursive additions or state-dependent FP8 errors.

For dyadic $d$ above the critical side and $v\le\epsilon/(1-\epsilon)$, the resulting width is
\[
 \Theta\!\left(d^3((1-\epsilon)v/\epsilon)^\beta\right),\qquad
 \beta=\frac{\ln(8/7)}{\ln(25/9)}=0.13070\ldots .
\]
Below that side one can use the seven-product recursion throughout. Thus at every fixed positive noise level the asymptotic order is cubic for the whole model, while this particular construction has a finite range of faster growth. The precision model of Liu~[4] concerns fixed programs. The FP8 measurements and rounding analyses in [5,13] concern additional sources of error.

\begin{figure}[tbp]
\centering\includegraphics[width=.92\linewidth]{precision.pdf}
\caption{Product counts at $v=2^{-12}$, $\epsilon=0.1$. The largest admissible dyadic inner block for common shrinkage is $32$. Beyond it the dashed curve continues the seven-product count after that implementation has exceeded tolerance. The lower bound (11) applies to all allowed implementations. The intermediate curves are schedules, and their separation from the lower bound is unresolved in general.}
\end{figure}

\subsection{Adjusting the coefficients separately changes the threshold}
Let a fixed dictionary consist of \(K\) unit Frobenius product atoms \(u_i\), with target unit tensor \(t\) in their span. For \(q\) levels use the dictionary of tensor words \(u_{i_1}\otimes\cdots\otimes u_{i_q}\), reordering modes to restore the sites. Each word remains a legitimate product. One can implement an arbitrary scalar coefficient per word by a readout, without changing these products. For a matrix \(U\) of all chosen unit atoms including repetitions and \(t_q=t^{\otimes q}\), the exact optimum over coefficients is \[
 \min_c\{\|t_q-Uc\|^2+v\|c\|^2\}
     =\langle t_q,(I+UU^\top/v)^{-1}t_q\rangle.
 \tag{P1}
\] This follows by singular value decomposition. With one copy per word, \(UU^\top=S^{\otimes q}\), \(S=\sum_i u_i u_i^\top\). Put probability \(\|\Pi_\lambda t\|^2\) on each positive eigenvalue \(\lambda\) of \(S\), using the spectral projections. Write \(I=-\log_2\lambda\). The risk is exactly \[
 \mathbb E\left[\frac1{1+2^{b-\sum_{\ell=1}^q I_\ell}}\right],
 \qquad b=\log_2(1/v).
 \tag{P2}
\] When \(V=\operatorname{Var}I>0\) this is \[
 1-\Phi\!\left((b-q\mu)/\sqrt{qV}\right)+O(q^{-1/2}),\quad \mu=EI,
\] uniformly over \(b\). The difference between the sigmoid and the tail indicator is bounded by \(2^{-|b-\sum I|}\). Sum over unit strips, each of mass \(O(q^{-1/2})\) by Berry--Esseen. Thus a prescribed error has exact threshold \[
 \log_2(1/v)=q\mu+\sqrt{qV}\,\Phi^{-1}(1-\epsilon)+O_\epsilon(1).
 \tag{P3}
\] At zero variance use the logistic formula directly. A common multiplier instead pays \(\log_2 E[2^I]\) per level when the nominal synthesis is the minimum-norm synthesis, strictly larger than \(\mu\) if the distribution is nonconstant. Formula (P1) is classical ridge regression. The tensor-word spectrum is the relevant distinction for noise scaling.
\subsection{The balanced seven-product dictionary}
Take the usual real seven products, using \(\operatorname{tr}(XYZ)\) so the third factor is the transpose of the readout. Conjugate all three coefficient matrices of each term by \(D\) with \(D^\top D=\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)\). Simultaneous conjugation preserves the trace tensor. geometry.py gives the full seven triples and verifies the exact target in double precision. The central term is \(I^{\otimes3}\). Each of the other six terms has three factor norms \(2/\sqrt3\). After unit normalization the synthesis coefficients for \(t\) are \(1,\sqrt{8/27},\ldots,\sqrt{8/27}\). Their squared sum is \(25/9\).

The central atom's inner product with each other atom is \(-3\sqrt6/32\). The six-by-six Gram block has diagonal one, two \(1/64\) off-diagonal entries and three \(-1/16\) entries in every row. Its row sum is \(27/32\). Therefore \(S\) preserves the plane spanned by the central vector \(e\) and the mean \(a\) of the other six. In orthonormal coordinates on that plane, \[
 e=(1,0),\quad t=(1/4,\sqrt{15}/4),\quad
 a=(t-e)/(6\sqrt{8/27}),\qquad S=ee^\top+6aa^\top.
\] Here \(t\cdot e=1/4\) follows from the two diagonal terms of the product tensor. Each of the six individual atoms projects to \(a\) by the equal overlaps with \(e\) and equal row sums. These formulas suffice to check the spectrum with a two-by-two calculation. The eigenvalues on the plane are about 0.35397557 and 1.48977443 with respective masses 0.97805009 and 0.02194991. Equation (P3) gives \[
     \mu=1.45276798\ldots\quad\text{versus}\quad\log_2(25/9)=1.47393119\ldots .
\] Thus the common-shrinkage threshold is already too pessimistic for optimal biased readout of the \emph{same} unreplicated terms. These coefficients can be computed by tensorized spectral inversion in \(O(qK^{q+1})\) arithmetic, without materializing a \(K^q\)-square matrix.

At $\epsilon=.1$ and $q=64$ the critical $\log_2(1/v)$ falls from $97.502$ to $97.305$ by finite spectral summation. At $q=1024$ it falls from $1512.475$ to $1500.328$. These are variance thresholds for the model. The large values of $q$ serve to test the asymptotics. As a direct check at $q=1,2,3$, solving the full ridge system at 19 dyadic variances each gave maximum absolute difference below $4\times10^{-15}$ from the spectral calculation.

\subsection{Matching exponent with repetition and omission}\label{repeats}
Allow up to \(K^q\) products, each an arbitrary word in the fixed dictionary, with freely chosen multiplicities and signed coefficients. The proof first permits a factor of two and then removes that factor. The converse allows \(K^q 2^{o(q)}\). No assumption of iid choices or exact nominal synthesis is imposed.

Let \(\mathcal D_m\) be the convex hull of the unit projectors of all length-\(m\) words. Define, in bits, \[
 D_m=\inf_{Q\in\mathcal D_m} -\langle t_m,\log_2 Q\,t_m\rangle,\qquad
 D_\infty=\inf_{m\ge1} D_m/m.
\] Infinite cost applies unless \(t_m\) is in the support of \(Q\). Tensoring admissible mixtures shows subadditivity, so \(D_\infty\) is the limit. Write \(r\) for the dimension of the span of the single-level atoms.

\textbf{Theorem 8.} If \(b/q=\log_2(1/v)/q\) stays strictly above \(D_\infty-\log_2 K\), the optimal loss tends to zero. If it stays strictly below, optimal loss tends to one. Moreover \[
 0\le D_m/m-D_\infty
 \le \frac{\log_2\binom{m+K-1}{K-1}+
             \log_2\binom{m+r^2-1}{r^2-1}}m .
 \tag{P4}
\] This is an exact asymptotic characterization of a dictionary class. The proof uses the idea of testing a pure tensor against a composite family of positive operators. It can be read directly as real matrix algebra.

\textbf{Upper bound.} Fix \(m\) and choose an admissible \(Q\) attaining the desired cost within arbitrary slack. For \(q=lm\), use the distribution over words realizing \(Q^{\otimes l}\). Give a word of probability \(p\) exactly \(\lceil K^q p\rceil\) copies, zero for zero mass. Their sum is at most \(2K^q\), and the frame operator is at least \(K^q Q^{\otimes l}\). Equation (P1), monotonicity of inverse in positive definite order and the law of large numbers as in (P2) prove convergence to zero when \(b/q+\log_2 K\) exceeds the normalized cost. At a fixed remainder \(q-lm<m\), append any full-support distribution of residual words. The residual spectral logarithm is bounded for the fixed block size and adds \(O_m(1)\) only. An alternative width cap \(cK^q\) with \(c>1\) uses \(\lceil(c-1)K^q p\rceil\), with only a constant change of scale.

\textbf{Lower bound by an explicit block test.} For a fixed \(m\) let \(N=\binom{m+K-1}{K-1}\). Form \(\tau\in\mathcal D_m\) by choosing a histogram of letters uniformly over all \(N\) possibilities and then a word uniformly in that histogram. This has full support on the tensor power of the single-level span. It is invariant under permutations of the \(m\) copies. The vector space of invariant matrices on that span has dimension at most \(H=\binom{m+r^2-1}{r^2-1}\), by counting orbits of coordinate-pair strings in a fixed orthonormal basis. All powers of \(\tau\) are in this space, so \(\tau\) has at most \(H\) distinct eigenvalues by the minimal polynomial.

For each eigenspace with nonzero component of \(t_m\), take the unit vector in the direction of that component. Denote these by \(f_i\), with eigenvalues \(\lambda_i\) and squared target overlaps \(p_i\). Each \(f_i\) is invariant under permutations since its spectral projection commutes with them. For any unit dictionary word \(u\), permutation averaging of its projector implies \[
     |\langle f_i,u\rangle|^2\le N\langle f_i,\tau f_i\rangle=N\lambda_i .
\] Associate to outcome \(i\) the likelihood factor \(p_i/(N\lambda_i)\), and use zero on the orthogonal complement of the \(f_i\)'s. With squared overlaps as probabilities the expectation of this factor on \textbf{every word} is at most one. On the target the mean log factor is \[
 \sum_i p_i\log_2[p_i/(N\lambda_i)]
   =-\langle t_m,\log_2\tau\,t_m\rangle-H_2(p)-\log_2 N
   \ge D_m-\log_2 H-\log_2 N.
\] Here \(H_2(p)\) denotes base-two Shannon entropy. Repeat this orthogonal measurement across \(l\) blocks. Let \(P\) project onto the joint outcomes whose total log factor exceeds \(l d'\) for any \(d'\) strictly less than that mean. On the target \(\|P t_q\|^2\to1\) by the law of large numbers. For every word, \(\|P u\|^2\le2^{-l d'}\) by the multiplicative expectation and Markov. Ignore the final incomplete block in the test.

Any candidate of loss at most one has \(\|c\|^2\le1/v\). With at most \(K^q2^{o(q)}\) columns, \[
 \|P Uc\|^2\le\|PU\|_F^2\|c\|^2
 \le 2^{q\log_2K+o(q)+b-l d'} .
\] When this vanishes the squared nominal error tends to at least one. Zero prediction attains one. Taking \(m\) large gives the converse since \(\log(NH)/m\to0\). To see (P4) for each fixed \(m\), compare its achieved test exponent with the upper bound. A test exponent greater than \(D_\infty\) would contradict achievability at a strictly intermediate rate. This comparison allows any positive \(v\), even above one.
\subsection{Exact width after integer rounding}
The achievability of Theorem 8 fits \textbf{exactly the original cap \(K^q\)} when words may be omitted or repeated. Let \(j=\lfloor\sqrt q\rfloor\). Build a low-bias auxiliary approximation \(B_j\) of \(t_j\) with a dictionary of at most \(K^j-1\) words and coefficient norm squared \(2^{O(j)}\), as follows.

If the dictionary is linearly dependent, synthesize \(t\) with a proper subset and take its tensor power. If the dictionary is independent and \(K\ge2\), let \(v_i\) be the unit vector in the dictionary span orthogonal to all atoms except \(i\), unique up to sign. These vectors are independent, so for some \(i\) we have \(|\langle v_i,t\rangle|<1\). Omit the all-\(i\) word. In the tensor span the remaining words span the orthogonal complement of \(v_i^{\otimes j}\). Project \(t_j\) onto them. The approximation has norm at most one and error norm \(|\langle v_i,t\rangle|^j\). Its coefficient norm is at most the inverse \(j\)-th power of the smallest singular value of the one-letter synthesis matrix, by using the full dictionary whose unique solution has a zero at the omitted word. The case \(K=1\) is immediate directly from (P2).

On the first \(q-j\) levels follow the mixture construction of Theorem 8, with counts \[
      \left\lceil\frac{K^{q-j}}{K^j-1}\,p_w\right\rceil .
\] The total count is at most \(K^{q-j}+K^{q-j}/(K^j-1)\). Tensor with the auxiliary approximation so the total fits \(K^q\). In optimizing the first-level coefficients take the effective variance \(v\) times the squared coefficient norm of \(B_j\), since the joint squared coefficient norm is the product of the two squared norms. The multiplicative change of variance and the loss of frame scale both cost only \(O(j)=o(q)\) bits, so the first part still has vanishing nominal error and vanishing variance cost above threshold. The product approximation has vanishing bias by the triangle inequality and \(\|B_j\|\le1\). This proves exact-cap achievability. At small \(q\) the explicit sufficient column of precision.csv uses \textbf{twice} the width as in the first construction. It is a separate finite-size table and does not use this asymptotic rounding device.
\subsection{Numerical bounds for the balanced family}
In the two-dimensional plane of the balanced calculation use the candidate \(Q=.24ee^\top+.76aa^\top\). This is the restriction of the true mixture with central probability .24 and the other six equiprobable. Its orthogonal complement decouples by the equal projections. The one-letter upper bound gives \(D_\infty-\log_2 7<1.3778\).

For a lower bound one can use any positive definite \(X\) on that plane. Project onto the plane at each copy and measure in an eigenbasis of \(X\), with zero likelihood assigned to the outside. Assign each in-plane outcome its eigenvalue divided by \(M_X=\max(e^\top Xe,a^\top Xa)\). On every atom the mean likelihood factor is at most one. The target log mean is \(\langle t,\log_2 X\,t\rangle-\log_2 M_X\). The same product test proves a lower bound by that quantity less \(\log_2 7\). With \(X=I+(2^{14}-1)rr^\top\), \(r=(1,4.149304)/\|(1,4.149304)\|\), the lower threshold exceeds 1.3746. Thus \[
 1.3746 < D_\infty-\log_2 7 < 1.3778.
\] The expressions and numerical checks are supplied in precision.py. This extra reduction uses term-dependent replication within the original asymptotic cap, along with signed scalar reweighting. The \textbf{global} crossover for all unrestricted subcubic product algorithms is still open. For \(R\asymp7^q\) the general necessary exponent for the gain variance is just \(3-\log_2 7\). None of the fixed-dictionary converses applies to arbitrary changes of basis at all levels, arbitrary output vectors outside the atom rays, or arbitrary rank decompositions.
\subsection{The exact symmetric reduction}
For a general dictionary of span dimension \(r\), the lower test in Theorem 8 can replace \(H=\binom{m+r^2-1}{r^2-1}\) by \(H'=\binom{m+r-1}{r-1}\). Only eigencomponents of \(t_m\) are counted. Each is permutation invariant and the symmetric subspace has dimension \(H'\). In fact the optimization \(D_m\) needs only this subspace. Each word projector, compressed onto the symmetric subspace, is the outer product of its symmetrized word with itself. Permuting copies does not change that compression. Averaging any word mixture over copy permutations makes the symmetric subspace invariant and retains exactly that compression.

For clarity, compression cannot increase the cost when \(t_m\) lies in the subspace. For a positive definite \(Q\) and an orthogonal projection \(P\), the upper left block of \((Q+sI)^{-1}\) is at least the inverse of the corresponding block of \(Q+sI\), by the Schur complement. Integrate that inequality using \[
           -\ln x=\int_0^\infty ((x+s)^{-1}-(1+s)^{-1})\,ds .
\] Apply first to \(Q+\epsilon I\) and pass to the limit if \(Q\) is singular. Equality holds for an invariant subspace. This verifies the symmetric reduction even though the projected atoms need not have unit norm.

Specialize to the balanced seven-letter dictionary above, with plane coordinates \(e=(1,0)\), \(t=(1/4,\sqrt{15}/4)\), \(a=(t-e)/(6\sqrt{8/27})\). Each noncentral unit atom projects onto \(a\). In addition their mean is \(a\), including in the full space. Thus uniform independent choice among the six noncentral letters at each such location leaves its plane compression unchanged and removes all off-diagonal blocks between the plane and its complement. The central atom lies in that plane. Consequently first projecting each factor to the plane and then symmetrizing is exact in cost, since the lower bound by compression is attained by that lifting of each mixture.

Let \(w_i\) be the orthogonal projection of a word with \(m-i\) copies of \(e\) and \(i\) copies of \(a\) onto the symmetric plane tensor power. In the normalized basis indexed by the number \(k\) of second-coordinate vectors, \(0\le k\le m\), set \(x=t^{\otimes m}\). Then \[
 (w_i)_k=
 \begin{cases}
 \displaystyle\frac{\binom ik}{\sqrt{\binom mk}}a_1^{i-k}a_2^k &k\le i,\\
 0 & k>i ,
 \end{cases}
 \qquad
 x_k=\sqrt{\binom mk}\,t_1^{m-k}t_2^k.
\] In particular \[
 D_m=\min_{p_i\ge0,\ \sum p_i=1}
       -x^\top\log_2\!\left(\sum_{i=0}^m p_i w_i w_i^\top\right)x .
 \tag{D1}
\] This is a convex problem in \(m+1\) variables and matrices of order \(m+1\). Conditioning for large \(m\) can be poor. The \(w_i\)'s form a basis by triangularity. Every coefficient of \(x\) in this basis is nonzero by expanding \(t=e+6\sqrt{8/27}a\). Hence every finite-cost optimizer is interior. Existence follows from lower semicontinuity on the compact simplex, since regularization by \(+\epsilon I\) gives continuous costs increasing to the extended cost.

The symmetric test in Theorem 8 can likewise use the \(m+1\) projected types and the \(m+1\)-dimensional subspace. Lift a uniform mixture over \(i\) as above. Every eigenvector in this subspace used by the test has the same overlap with each word of that type. Thus the factor \(N\) in that proof is \(m+1\) and there are at most \(m+1\) target components. Consequently \[
                 0\le D_m/m-D_\infty\le2\log_2(m+1)/m . \tag{D2}
\]
\subsection{Every finite block leaves room for improvement}
\textbf{Proposition 9.} For the balanced seven-letter family, \[
                         D_{2m}<2D_m \qquad (m\ge1).
\] In particular \(D_\infty<D_m/m\) at every finite block size. The gain can be extremely small. The strict statement below is analytic, independently of numerical conditioning.

Fix an optimizer \(p\) of (D1) and write \(S=\sum p_i w_iw_i^\top\). For any \(i\), let \(H_i=w_iw_i^\top-S\). On two blocks the perturbation \[
                         S\otimes S+\epsilon H_i\otimes H_i
\] is a feasible compressed mixture for all sufficiently small \(|\epsilon|\). Indeed its coefficients in the product dictionary of the projected types are \(p_jp_k+\epsilon(\mathbf1_{\{i=j\}}-p_j)(\mathbf1_{\{i=k\}}-p_k)\), of sum one and strictly positive near zero. The independent uniform lift at both blocks makes each block's compressed space reducing, so the full \(2m\)-level feasible cost is exactly the cost on \(x\otimes x\) of this matrix. It need not be symmetric under permutations crossing the two blocks.

We prove the derivative of the \textbf{positive} log expectation at zero is strictly positive for at least one \(i\). Use natural logarithms for derivatives. Group the eigenvalues \(\lambda>0\) of \(S\) into distinct values and write \(x_\lambda=\Pi_\lambda x\). For a real symmetric \(H\) put \[
 c_{\lambda\mu}=\frac{x_\lambda^\top H x_\mu}{\sqrt{\lambda\mu}},
 \qquad c_r=\sum_{\lambda/\mu=r}c_{\lambda\mu}.
\] The derivative of \(\ln A\) in direction \(B\) is \(\int_0^\infty(A+tI)^{-1}B(A+tI)^{-1}dt\) by the integral representation above. For \(A=S\otimes S,\ B=H\otimes H\), the derivative of the log expectation is therefore \[
 \sum_{\lambda,\mu,\nu,\xi} c_{\lambda\mu}c_{\nu\xi}
   \int_0^\infty \frac{\sqrt{\lambda\nu\,\mu\xi}}{(\lambda\nu+t)(\mu\xi+t)}\,dt
 =\int_0^\infty\left(\sum_r c_r\,\frac{\sqrt r}{r+u}\right)^2 du .
 \tag{D3}
\] For the equality interchange \(\nu,\xi\) by symmetry, then substitute \(t=\mu\xi\,u\) \textbf{in the interchanged sum}, whose denominators are \((\lambda\xi+t)(\mu\nu+t)\). The resulting factors depend on \(r=\lambda/\mu\) and \(r'=\nu/\xi\) respectively. Distinct poles imply the integral vanishes exactly when all grouped coefficients \(c_r\) vanish.

Suppose it vanished for \(H_i\) for every \(i\). For a given \(i\), let \(b_\lambda=w_i^\top x_\lambda/\sqrt{\lambda}\). The grouped coefficients of \(H_i\) have the form \[
                c_r=\sum_{\lambda/\mu=r} b_\lambda b_\mu
                                      -\mathbf1_{\{r=1\}},
\] since \(\|x\|=1\). Thus \(\sum b_\lambda^2=1\). If two or more \(b_\lambda\)'s are nonzero, the ratio of the largest to the smallest eigenvalues among them has just one nonzero contributing ordered pair. Its coefficient cannot vanish. Hence \(w_i\) sees exactly one eigenspace through \(x\), with corresponding squared overlap \((w_i^\top x)^2=\lambda_i\).

But the \(m+1\) values \[
             (w_i^\top x)^2=(1/16)^{m-i}(27/512)^i
\] are all distinct. Each must be a different eigenvalue with nonzero target component. Since the space has dimension \(m+1\), every eigenspace is one-dimensional. Each \(w_i\) would therefore lie along its own eigenvector and these vectors would be mutually orthogonal. This is false, already \(w_0^\top w_1=a_1\ne0\). The contradiction proves positivity in (D3) for some feasible perturbation. Choosing a sufficiently small positive \(\epsilon\) strictly reduces the cost, proving the theorem.

Thus identifying the repeated-word threshold with the best single-letter distribution, or even the best fixed-length block distribution, is invalid here. This does not improve the global lower bound for arbitrary subcubic algorithms. The numerical values in power.csv are exploratory, and the rigorous numeric interval above still applies. The strictness proof builds on the composite-testing viewpoint of Berta, Brandão and Hirche {[}14{]}, where the need for regularization in other families is already established.

\section{Compositional sign rules on fused inputs}\label{comp}
Keep the fused input model of Section 1. At each of a fixed number \(d\ge2\) of sites a training example contains a table of independent fair signs indexed by \textbf{entire length-\(n\)} local tuples. Tables are independent. The support alphabet \(\mathcal S\) has size \(a\ge2\), all \(p_s>0\). A full assignment is determined by its local tuples. Write \[
 F_\theta(X)=\sum_{s^n}\sqrt{p^n(s^n)}\,\theta(s^n)\prod_{v=1}^d X_{v,s_v^n},
 \quad \theta(s^n)=\prod_{i=1}^n\theta_i(s_i),\quad
 Y=F_\theta(X)+\sigma Z,
\] where \(Z\) is standard Gaussian and \(\sigma>0\). Training samples are independent. Test predictions use at most \(R\) noisy separable products with the original conditional moment law of positive gain variance \(v_0\). Risk is mean squared error against the clean test function. Denote the minimax value by \(L_n^{\rm comp}(m,R)\). Every shared index is visible at two or more sites as in Section 1.

Let \(T\) be the nonnegative one-level tensor, with entry \(\sqrt{p_s}\) at the tuple of local indices for \(s\) and zero off support. Call the following assumption (C).

\textbf{(C)} Every flattening of \(T\) across a nonempty proper subset of sites has rank at least two.

This holds when the hypergraph connecting sites through nonconstant shared variables is connected. In that case each cut has a common nonconstant variable on both sides. Two assignments with different values on that variable select a diagonal two-by-two minor with nonzero diagonal and zero cross entries. In particular the assumption covers arbitrary positive distributions on a single shared index and fully varying triangle tables.

Write \(h_n=(n(a-1)+1)\ln2\) nats, \[
 C_\sigma=\tfrac12\ln(1+1/\sigma^2),\qquad V_\sigma=\frac1{1+\sigma^2}.
\] The variance here is the information-density variance for an iid Gaussian codebook [15]. The inputs have unit second moment and no shell constraint. Let \(H,V\) denote the original entropy and information variance in \textbf{bits}. With \(V>0\) define \[
 S_n(m)=\Phi\!\left(\frac{m C_\sigma-h_n}{\sqrt{m V_\sigma}}\right),\qquad
 G_n(R)=\Phi\!\left(\frac{\log_2 R+\tfrac12\log_2 n-nH}{\sqrt{nV}}\right).
\]

\textbf{Theorem 10 (compositional signs).} For fixed \(p,\sigma,v_0\), under (C) and \(V>0\), uniformly in \(m,R\ge1\), \[
 \boxed{L_n^{\rm comp}(m,R)=1-S_n(m)\,G_n(R)
                  +O(n^{-1/2}).}
 \tag{C1}
\] The sample transition is at \(m=h_n/C_\sigma\), with window of order \(\sqrt n\). The noisy-product transition stays exponential. At fixed nontrivial tolerance, if \(m C_\sigma-h_n\) grows linearly and positively in \(n\), the optimal \(\log_2 R\) is the original \(nH+\sqrt{nV}\Phi^{-1}(1-\epsilon)-\tfrac12\log_2 n+O(1)\). For every allowed pattern, including disconnected systems, and even at \(V=0\), the minimum samples with unrestricted product budget at fixed \(0<\epsilon<1\) have order \(\Theta(n)\).

The proof includes no polynomial-time decoder. The input tables themselves can have exponentially many entries. The calculation below shows that reading only polynomially many coordinates cannot work, even with polynomially many extra scalar labels, in a basic subcase.
\subsection{Hypothesis geometry and a coarse result for every pattern}
Fix a reference symbol, normalize every \(\theta_i\) to be positive there, and retain a separate overall sign. This is a unique parametrization by a binary sign and \(n\) letters from a set of \(2^{a-1}\) choices. Hence \(h_n\) is the log cardinality. The \(L^2\) correlation of two functions is the overall sign product times the product of their \(n\) local \(p\)-weighted correlations. If they differ at \(j\) normalized locations, its magnitude is at most \(\kappa^j\), where \(\kappa=1-2\min p_s<1\). Different hypotheses therefore have squared distance at least \(4\min p_s\). The only case with zero normalized disagreements but different hypotheses is the opposite overall sign.

There is a useful small list property. Fix an arbitrary center \(B\in L^2\). If \(\|B-F_\theta\|^2<1-\delta\), then \(B\ne0\) and \[
 \langle B/\|B\|,F_\theta\rangle>(\|B\|^2+\delta)/(2\|B\|)\ge\sqrt\delta .
\] Select a maximal subset of such hypotheses separated by at least \(J\) normalized disagreements with \(\kappa^J\le\delta/2\), taking \(J=1\) when \(\kappa=0\). If the subset has size \(N\), pairing its sum with the unit center yields \(N^2\delta\le N+N(N-1)\delta/2\), so \(N\le2/\delta\). Maximality covers the list by that many Hamming neighborhoods. Its logarithm is at most \[
 \ln(4/\delta)+\ln\left[\sum_{j=0}^{J-1}\binom nj(2^{a-1}-1)^j\right].
\] At \(\delta=1/n\) this is \(O(\ln^2 n)\). At any fixed positive \(\delta\) it is \(O(\ln n)\).

For a uniform hypothesis and all \(m\) observations, mutual information is at most \(m C_\sigma\) by Gaussian maximum entropy, subadditivity and unit second moment, since the tables are independent of the hypothesis. If average risk is bounded below one by a constant then the learned nominal mean predictor has squared distance below \(1-\delta\) with probability bounded away from zero for some fixed \(\delta>0\), by nonnegativity and Markov. A list of the size above succeeds with that probability. Recording its success indicator and bounding the two conditional entropies gives \(m C_\sigma\ge\Omega(n)\).

Conversely maximum likelihood distinguishes any two separated hypotheses with pairwise error at most \(e^{-c m}\) for a common \(c>0\). Conditional Gaussian likelihood testing gives the bound \([E\exp(-(F_\theta-F_{\theta'})^2/(8\sigma^2))]^m\). A degree-\(d\) multilinear Rademacher polynomial has fourth moment at most \(9^d\) times squared second moment by hypercontractivity. Paley--Zygmund on the squared difference gives a probability bounded away from zero that it exceeds \(2\min p_s\). This proves the exponential bound. Union over the finite class now proves \(m=O(n)\) suffices with exponentially small error for a large enough constant. Conditional on correct recovery the known-sign product constructions apply. One can always bound prediction loss under the wrong signs by a constant by using a construction with nominal norm at most one and bounded integrated variance, or zero for an insufficient budget. This proves the coarse sample claim.
\subsection{Two predictions on the same tables}\label{twopred}
Here is a quantitative approximation related to invariance principles for homogeneous sums [16], used only under (C). Constants can depend on the fixed tensor and site count. Put \[
 \tau=\max_{\varnothing\ne A\subsetneq[d]}
 \|(T_{A\mid A^c})^\top T_{A\mid A^c}\|_F^2<1 .
\] The inequality follows from rank at least two and unit Frobenius norm. Let \(F,F'\) be any two hypotheses and \(\rho=E FF'\). For \(W=(F,F')\) and \(N\) Gaussian with matching covariance, possibly singular, we claim for bounded smooth \(f:\mathbb R^2\to\mathbb R\), \[
 |E f(W)-E f(N)|
 \le C e^{-c n}\max_{j=2,4}\|\nabla^j f\|_\infty .
 \tag{C2}
\] Here the norms can be maxima over partial derivatives. The same proof gives \(E F^4=3+O(e^{-cn})\).

Condition on all sites except the first. Write \(W=\sum_i X_{1,i}a_i\) with \(a_i\in\mathbb R^2\) determined by the remaining sites. By fourth-moment hypercontractivity, \[
 E\sum_i\|a_i\|^4\le C_d\sum_i (p_1^n(i))^2\le C_d\tau^n,
\] where \(p_1\) is the local marginal and the sum of squared diagonal entries is bounded by the squared Frobenius norm of the reduced Gram matrix. Replacing the first table signs by independent standard Gaussians one at a time costs \(O(\tau^n\|\nabla^4 f\|_\infty)\) by Taylor expansion through degree three and matching moments. The result conditional on the other tables is Gaussian with covariance \(Q=\sum_i a_i a_i^\top\).

Each entry of \(Q\) has variance at most \(3^{d-1}\tau^n\). Expand its variance on four assignments numbered 1 through 4, with local indices paired \(12,34\) at the first site. On every other site the sign expectation requires an even multiplicity, hence at least one of the three pairings. The subtracted product of expectations removes exactly the cases paired \(12,34\) everywhere. For the remaining terms, take absolute values, ignore coefficient signs and sum over possible site pairing patterns. Group sites by pairings into \(A=(12,34), B=(13,24), C=(14,23)\), with the first site in \(A\) and \(B\cup C\ne\varnothing\). Set \(D=(T_{A\mid A^c})^\top T_{A\mid A^c}\) for one level. The nonnegative sum for a fixed pattern is the \(n\)-th power of \[
 \sum_{b,b',c,c'} D_{bc,b'c'} D_{bc',b'c}\le\|D\|_F^2\le\tau
\] by Cauchy--Schwarz, including cases where \(B\) or \(C\) is empty. This proves the variance estimate with no independence assumption on assignments within \(p\). Gaussian covariance interpolation from \(Q\) to \(EQ\) costs \(O(\tau^{n/2}\|\nabla^2 f\|_\infty)\) by the expected absolute covariance deviation. Add independent infinitesimal Gaussian noise and pass to the limit for singular matrices. This proves (C2). For the fourth moment use \(E[F^4\mid(a_i)]=3Q_{11}^2-2\sum_i a_{i1}^4\).
\subsection{The score under the true law}
Compare the true joint law of a uniform hypothesis, all tables and observations to a reference law retaining the exact table and hypothesis distribution but replacing each label by an independent \(N(0,1+\sigma^2)\) variable. The one-record log likelihood ratio under the true law is \[
 J=C_\sigma+\frac{F^2+2\sigma F Z-Z^2}{2(1+\sigma^2)} .
\] It has mean \(C_\sigma\), variance \(V_\sigma+O(e^{-cn})\) by the fourth moment above, and bounded third absolute centered moment by fixed-degree hypercontractivity. Given the hypothesis, separate records are independent. All bounds are uniform in the hypothesis. Let \(J_m\) be the sum. Berry--Esseen gives the corresponding normal approximation with error \(O(m^{-1/2}+e^{-cn})\).

Take $c_1 n\le m\le c_2 n$, with fixed $0<c_1<(a-1)\ln2/C_\sigma<c_2$. Write $M=e^{h_n}$ and $h=\ln M$. In what follows $s=\sigma^2$ denotes a variance. Each $F_\theta$ is a unit vector in the clean test Hilbert space. Use the same notation for its value on a training input when the argument is shown.
\subsection{Comparison conditional on observed labels}
Use the null law with original independent tables \(X_1,\ldots,X_m\) and independent label vector \(y\) with iid \(N(0,1+s)\) coordinates. For example \(i\) and scalar prediction \(x\) write \[
 j_i(x)=C_\sigma+\frac{y_i^2}{2(1+s)}-\frac{(y_i-x)^2}{2s},\qquad
 J_\theta=\sum_i j_i(F_\theta(X_i)).
\] Then \(e^{J_\theta}\) is the joint likelihood ratio under \(\theta\). Denote integration over tables alone, with \(y\) fixed, by \(E_X\). Restrict to \(\mathcal Y=\{\max_i |y_i|\le n^{1/4}\}\). Under a true hypothesis, \(\Pr(\mathcal Y^c)=o(n^{-1/2})\) uniformly, by the bounded eighth moments of \(F\) from fixed-degree hypercontractivity and a union bound. In fact the eighth moment already gives \(O(n^{-1})\). This restriction is also harmless under the null.

Call a pair far if its normalized locations disagree on more than \(\delta n\) coordinates, with a fixed small \(\delta>0\) chosen below. For fixed \(y\in\mathcal Y\) and any \(C^4\) test \(f\) with absolute value and derivatives through order four bounded by a constant, uniformly in any translations of its arguments, one has \[
 \begin{split}
 E_X e^{J_\theta} f(J_\theta)
       &= E f(L)+O(e^{-cn}),\\
 E_X e^{J_\theta+J_\eta} f(J_\theta,J_\eta)
       &= E f(L,L')+O(e^{-cn})\qquad(\theta,\eta\ \text{far}).
 \end{split}\tag{L1}
\] Here \(L,L'\) are independent, each distributed as \(\sum_i j_i(G_i)\) under independent \[
             G_i\sim N(y_i/(1+s),s/(1+s)).
\] The expectations on the right hold the same \(y\) fixed.

For proof, use the two-prediction bound (C2) separately on each record. A far pair has covariance \(O(e^{-c n})\), so the matching bivariate Gaussian may be changed to two independent standard Gaussians at that cost times the second derivative bound by covariance interpolation. For one record integrate against the positive weight \(e^{j_i(x)}\) or \(e^{j_i(x)+j_i(x')}\). The resulting smooth test, with all other records contributing arbitrary translations to the arguments of \(f\), has derivatives through order four bounded by \(C_s e^{C_s y_i^2}\). Indeed every derivative produces only fixed-degree polynomials in \(y_i-x\) and \(y_i-x'\) multiplying the negative quadratic exponentials. Hence the one-step error is \(O(e^{-c'n})\) on \(\mathcal Y\). Under the independent standard Gaussian comparison the weight has expectation one and leaves precisely the conditional Gaussian draws stated above. Taking \(f=1\) first shows that the total mass of each actual tilted record is \(1+O(e^{-c'n})\). A telescoping product replacement therefore costs at most \(Cm e^{-c'n}(1+Ce^{-c'n})^m\), proving (L1). There is no conditioning on a possibly rare passing event.
\subsection{Uniform local density bounds}
Under this Gaussian conditional law, with \(r=\|y\|^2/(1+s)\), \[
          L=m C_\sigma+r/2-\frac1{2(1+s)}\chi^2_m(s r)
\] where the noncentrality parameter is \(sr\). The random variable \(\chi^2_m(sr)\) is the sum of squares of \(m\) independent unit-variance normals with squared mean vector norm \(sr\). Its characteristic function has modulus \((1+4t^2)^{-m/4}\exp[-2sr\, t^2/(1+4t^2)]\). By Fourier inversion the density \(f_y\) of \(L\) and its derivative satisfy \[
  \sup_x f_y(x)\le C/\sqrt m,\qquad
  \sup_x |f_y'(x)|\le C/m
  \tag{L2}
\] uniformly in \(y\) for all sufficiently large \(m\). Integrate the displayed modulus against 1 and \(|t|\), respectively, dropping the exponential. The integrals are \(O(1/\sqrt m)\) and \(O(1/m)\) by the beta integral or by splitting at \(|t|=1\). The affine rescaling contributes only constants depending on \(s\).

Write \(B_y(x)=\Pr(L\le x)\). Integrating the triangle of slope \(C/m\) below the graph to the left of \(x\) gives \[
                         f_y(x)\le C\sqrt{B_y(x)/m}. \tag{L3}
\] This elementary tail-dependent density estimate controls the moving lower cutoff even where the conditional left tail is small.
\subsection{Achievability without score slack}
Take the largest training likelihood score if at least \(h\), and otherwise abstain. Under the true hypothesis the probability of exceeding \(h\) is \(S_n(m)+O(n^{-1/2})\) by the record information-density Berry--Esseen calculation above. Near false candidates can win with probability exponentially small in \(n\) after summing over their number, choosing \(\delta\) small relative to the pairwise Hellinger exponent and \(c_1\). This also covers the opposite overall sign with zero normalized disagreements.

Fix a far false candidate \(\eta\). Choose a smooth cutoff \(\psi\) between zero and one, equal to zero on \((-\infty,-1]\) and one on \([0,\infty)\). Then \(g(w)=e^{-w}\psi(w)\) is uniformly bounded along with its first four derivatives. On \(\mathcal Y\), conditional on the fixed reference labels, \[
 E_X e^{J_\theta}\mathbf1_{\{J_\eta\ge h\}}
 \le e^{-h}E_X e^{J_\theta+J_\eta}g(J_\eta-h)
 \le \frac1M\left(C/\sqrt m+O(e^{-cn})\right).
\] Use (L1) followed by (L2) and integrability of \(g\). Integrate against the reference label law, sum over far candidates, and add the true-law probability of \(\mathcal Y^c\) just once. The total wrong-selection probability is \(O(1/\sqrt n)\). Thus correct selection has probability at least \(S_n(m)-O(1/\sqrt n)\). Use the known-sign width construction upon selection and zero on abstention. Its loss is \(1-G_n(R)+O(n^{-1/2})\) on correct selection and bounded on incorrect selection, as verified next.
When decoding abstains, use zero with risk one. Otherwise use the known-sign construction on the estimated hypothesis. For \(b=\log_2 R+\tfrac12\log_2 n\), discard coordinates of information above \(b\); on the rest take the reweighted random products of Eq. (6) with the known coefficients. Their conditional mean over construction randomness equals that truncated hypothesis and has norm at most one. The integrated variance is \(O(n^{-1/2})\) from the backward strip sum at this \(b\). Consequently the loss averaged over construction randomness is at most \(1-G_n(R)+O(n^{-1/2})\) if correct and \(4+O(n^{-1/2})\) if wrong. This proves achievability in (C1) for \(m=\Theta(n)\).
\subsection{Converse by the variance of the low-score mixture}
Give \(\theta\) a uniform prior. For each \(y\) let \(b=B_y(h)\). Use a large fixed \(K\). When \(y\notin\mathcal Y\) or \(b<K/\sqrt m\), set all low-score weights to zero. Otherwise put \(h'=h+\ln b\) and \[
       w_\theta=M^{-1} e^{J_\theta}\psi(h'-J_\theta-1),
       \quad A=\sum_\theta w_\theta,\quad W=\sum_\theta w_\theta F_\theta .
       \tag{L4}
\] These are nonnegative subweights of the original mixture. Only scores below \(h'\le h\) contribute. For a retained \(y\), put \(a=E\psi(h'-L-1)\). Then (L3) gives \[
 0\le b-a\le C(1+|\ln b|)\sqrt{b/m}\le C_0/\sqrt m .
\] For \(K\ge 2C_0\), \(a\ge b/2\). The dependence on \(b\) inside the logarithm is important. A single fixed downward shift of order \(\ln n\) would lose a logarithmic factor at typical labels. By (L1), \(E_X A=a+O(e^{-cn})\). Under the reference law, \[
              E A=1-S_n(m)+O(n^{-1/2}). \tag{L5}
\] Indeed when \(y\) has the reference law, \(L\) has the unconditional information-density sum for a unit-power iid Gaussian input and noise \(s\), with mean \(m C_\sigma\) and variance \(m V_\sigma\). Berry--Esseen gives \(E b=1-S_n(m)+O(m^{-1/2})\). Removing small \(b\)'s costs at most \(K/\sqrt m\) and removing atypical labels costs exponentially little.

On the retained labels, (L1) and (L2) imply the diagonal bound \[
 E_X\sum_\theta w_\theta^2
     \le b\,\big(C/\sqrt m+O(e^{-cn})\big).
 \tag{L6}
\] In fact \(w_\theta^2=(b/M)e^{J_\theta}g_0(J_\theta-h')\) with \(g_0(u)=e^u\psi(-u-1)^2\), a bounded integrable smooth function with bounded derivatives. For distinct far pairs (L1) gives \(E_X w_\theta w_\eta=M^{-2}(a^2+O(e^{-cn}))\). Their Hilbert correlations are exponentially small. For near distinct pairs use \(0\le w_\theta\le1\) to bound the product by the geometric mean. Integrating \textbf{over the reference labels as well}, the total contribution is bounded by \[
 \frac1M\sum_{\text{near},\,\theta\ne\eta}
     \left[E_X \exp\!\left(-\frac{(F_\theta(X)-F_\eta(X))^2}{8s}\right)\right]^m
             \le C e^{-cn}. \tag{L7}
\] This is the same pairwise Hellinger comparison as for decoding. The restriction to retained labels can be dropped for the nonnegative upper bound. On those labels \(1/a\le2\sqrt m/K\), so dividing the integrated near bound by \(a\) also costs exponentially little.

Use the convention \(\|W\|^2/A=0\) at \(A=0\). Since \(\|W\|\le A\), one has \[
 \frac{\|W\|^2}A\le\frac{2}{a}\big(\|W\|^2+(A-a)^2\big).
\] If \(A\ge a/2\) use the first term, otherwise use \(A\le2(A-a)^2/a\). In \(E_X\|W\|^2\) the far terms are negligible by their correlations. In \(E_X(A-a)^2\) they contribute at most \(a^2+O(e^{-cn})\) to \(E_X A^2\), canceled by the two centering terms. The diagonal bound divided by \(a\) is \(O(1/\sqrt m)\), and (L7) controls the remaining terms after integration. Thus \[
                     E\big[\|W\|^2/A\big]\le C/\sqrt n . \tag{L8}
\] This controls the squared improvement on the low-score population without a union over a list.

For any nominal learned test predictor \(B\), the low-score contribution to reference-weighted expected risk conditional on the realized tables and labels is at least \[
         \sum_\theta w_\theta\|B-F_\theta\|^2
             \ge A-\|W\|^2/A,
\] by Hilbert space least squares. Nonnegative gain variance can only raise it. Every residual weight \(e^{J_\theta}/M-w_\theta\) pays at least \(1-G_n(R)-C/\sqrt n\) conditionally, by the known-teacher converse of Section 2 applied to the realized predictor. Combining (L5) and (L8) proves the minimax lower bound. No claim about the actual probability of exact maximum-likelihood recovery to this precision is needed.
\subsection{Uniformity and quantiles}
To extend uniformly, choose constants \(0<c_1< (a-1)\ln2/C_\sigma<c_2\). Below \(c_1 n\) use monotonicity of risk in the sample count for the converse and zero for the upper bound. Above \(c_2 n\), discard samples beyond that threshold for the upper bound and use the known-teacher converse. On either side the normal tail terms at the fixed endpoint differ exponentially little from zero or one.
At unlimited width the limiting risk is \(1-S_n(m)+O(1/\sqrt n)\). A quantile \(0<\epsilon<1\) lies where the derivative of the normal argument in \(m\) has order \(n^{-1/2}\) and the normal density stays positive. Hence the minimum sample count is \[
 \frac{h_n}{C_\sigma}
 +\Phi^{-1}(1-\epsilon)\sqrt{\frac{h_n V_\sigma}{C_\sigma^3}}
 +O_\epsilon(1).
\] The same \(O(1)\) inversion applies at a fixed product budget sequence with \(G_n(R)\ge1-\epsilon+c\) for fixed \(c>0\), replacing \(1-\epsilon\) inside the normal quantile by \((1-\epsilon)/G_n(R)\). Symmetrically one obtains \(O(1)\) bits for the width quantile when the sample success stays a fixed constant above \(1-\epsilon\). Both conclusions concern fixed nondegenerate points. At the limiting boundary where the other resource barely suffices, the inverse normal density need not be bounded.
The same argument for \(V=0\) gives the sample transition with unrestricted product budget under (C). With uniform \(p\), the product requirement at fixed tolerance is \(\Theta(a^n)\). No normal approximation with zero denominator is used.
\subsection{An exponential coordinate-access obstruction}
A polynomial sample count does not imply efficient training on the fused tables. Consider the subcase of one shared nonconstant index, with two or more independent sites all observing that same index. Distinct fused indices then have independent fair product signs. Suppose \(m\le n^B\) labels are free, the learner can read individual entries adaptively from those \(m\) examples, and the final predictor may use arbitrary computation and unrestricted products. For any fixed \(\eta>0\), \textbf{at most \(2^{n(H-\eta)}\) individual training-table probes force risk \(1-o(1)\)} for the compositional family. This holds even for fixed positive Gaussian noise and unbounded local computation. For \(V=0\) take \(H=\log_2 a\).

Let \(Q\) be the probe cap. The sum \(M_Q\) of the \(Q\) largest index masses \(p^n\) is at most \[
 \Pr(I_n<n(H-\eta/2))+Q2^{-n(H-\eta/2)}\le e^{-cn}
\] by bounded independent information increments. If \(Q<1\) no inspection is possible. Compare with a null experiment drawing the same labels from their correct marginal law independently of the input tables. This marginal is the same for every hypothesis by sign symmetry. Fix a hypothesis and all public coins. A transcript path exposes individual table signs. An index is completed once all its sites in that example have been read. Conditional on the fixed exposed assignments alone, every remaining product sign with an unexposed factor is fair and independent of all other incomplete product signs.

Under the null and conditional on all labels, each newly completed product contributes a centered martingale increment to the known sum in its example. The final unseen factor is a fresh fair sign. The expected sum of squares of the resulting known sums \(D_j\) over examples is at most \(m M_Q\). With probability tending to one all these sums are exponentially small, e.g.~at most \(M_Q^{1/4}\) by Markov. Also \(\max_j|Y_j|\le C\sqrt{\ln n}\) with probability tending to one by the uniform sub-Gaussian bound on a weighted sum of independent signs plus Gaussian noise.

To compare transcript densities at a fixed path and label vector, the deterministic adaptive choice contributes only consistency indicators with that path. The table cylinder probabilities are identical. In example \(j\), the true conditional density on that cylinder is the Gaussian convolution of \(D_j\) plus the remaining independent signs. The null marginal uses in its place an independent centered sum on the completed indices with variance at most \(M_Q\). The uniform derivative bound on the Gaussian density bounds the difference pointwise by \(C_\sigma'(|D_j|+\sqrt{M_Q})\). On the typical label range the null marginal density is at least \(n^{-C'}\) for a fixed \(C'\), by restricting the clean sum to \([-2,2]\), which has probability at least \(3/4\). Hence the joint likelihood ratio, the product of these \(m\) factors, is \(1+o(1)\) on an event of null probability tending to one, uniformly over the hypothesis. Total variation tends to zero by integrating the minimum of the two densities. This path calculation avoids conditioning the unknown signs on an adaptively chosen address while forgetting the labels that drove that choice.

Under the null the small-list argument forbids nontrivial average squared prediction, as the hypothesis is independent of the transcript. Transferring the small-list event by total variation proves the lower bound. Conversely read only indices of information \(\le nH+n^{2/3}\); there are at most \(2^{nH+n^{2/3}}\). The omitted random sum in each label is independent of the kept coordinates, mean zero and uniformly sub-Gaussian with variance proxy at most one. Pairwise likelihood comparison using squared loss on the restricted inputs, the fixed distance gap after deleting \(o(1)\) mass and the same fourth-moment argument as in the coarse sample proof give recovery with \(O(n)\) samples and exponentially small error. This matches the \textbf{probe exponent \(H\)}. Searching the hypotheses is still exponential. Parallel token patches, extra probes or a compressed input oracle are different statistical experiments.
\subsection{Other sign classes and finite-size diagnostics}
The heaviest coefficient has magnitude \(p_{\max}^{n/2}\). Its empirical correlation with labels has variance \((1+\sigma^2-p_{\max}^n)/m\). Resolving the sign at constant signal-to-standard-error ratio by that method would require exponentially many samples. The linear sample result uses the whole predicted scalar, and the probe converse rules out a polynomial number of individual entry probes for the stated subcase.

For a general class of sign functions of VC dimension \(D\), direct counting on a domain of size \(a^n\) yields a log cardinality bound of order \(Dn\ln a\). A sharper fixed-accuracy statistical bound is possible by covering. In weighted Hamming distance under \(p^n\), take a maximal \(\delta\)-separated set of size \(N\). Drawing \(\lceil(2\ln N+1)/\delta\rceil\) independent indices distinguishes all its hypotheses with positive probability by a union bound. Sauer's lemma then gives \(\ln N=O_\delta(D)\) for \(D\ge1\). Indeed when the sample count exceeds \(D\), writing \(x=\ln N/D\) gives \(x\le\ln(C_\delta(1+x))\), and otherwise the conclusion is immediate. Maximality yields a \(\delta\)-net with squared \(L^2\) distance at most \(4\delta\). Estimate the squared prediction loss of each net point by a median of means on independent training records. Its variance is bounded uniformly by the fourth-moment argument above and the fixed Gaussian variance. A constant number of records per group at fixed tolerance and \(O_\delta(1+\ln N)\) groups suffice to control every loss simultaneously to \(\delta\) except with probability \(\delta\). Selecting the smallest estimated loss yields \(O(\delta)\) expected prediction risk before product noise since the noise floor is common and any sign pair is at squared distance at most four. For unrestricted products, repetition makes the extra risk arbitrarily small. Thus \(O_\epsilon(1+D)\) noisy examples suffice for fixed error. This does not supply efficient enumeration or a unique notion of metric dimension.

The script capacity.py separately evaluates exact maximum likelihood via a Walsh transform on two fused tables sharing one binary index with \(p=(.7,.3)\), \(\sigma=1\). There are 256 independent trials per depth and four nested sample budgets per trial. At the nominal center \(m=2(n+1)\), observed exact recovery was .711, .641 and .695 for \(n=4,8,12\), respectively. These small instances show substantial finite-length differences from the limiting half-success value. Exact identification is stricter than obtaining partial prediction improvement, and the theorem describes an asymptotic window. The raw outcomes, input-generation seeds, predicted scores and summaries are retained in capacity\_raw.csv, capacity.py and capacity.csv. No curve fit or claim of finite-size agreement is made.

A separate 512-trial calculation per depth uses the exact posterior at the nominal center. For $n=4,7,10$ the average squared improvement over zero of the posterior mean at unlimited width was $.630,.594,.579$, respectively. In this calculation the corresponding maximum-likelihood identification rates were $.678,.666,.668$. The two quantities differ at these lengths. The posterior calculation uses a uniform prior and does not by itself estimate a worst-case prediction curve. The Gaussian comparison above uses a nontrivial flattening at every cut. A product of independent standardized sums from two disconnected components can have fourth moment tending to nine, as both sums tend separately to independent normals with bounded higher moments.

\section{Masked attention scores and a trained bilinear model}\label{attention}
For independent isotropic query and key matrices, a fixed bipartite mask, separate local encoders, linear readout of scalar products and the conditional product gain covariance, Eq. (11) and Theorem 6 apply to the pre-softmax scores \(QK^\top\) on the mask. Dividing scores by \(\sqrt d\) just rescales unnormalized error. Actual self-attention can violate these assumptions. Queries and keys generated from the same tokens can be correlated, hidden features can be anisotropic, gains can have signal-dependent variance and softmax and value aggregation change the target.

One global row alone is a star. A global row \textbf{and} a global column in a sequence of length at least two form a double star before adding other edges. The double star is four-cycle free and fails equality at \(P+1\) for \(d\ge2\) by Theorem 6. With two globals or sufficient local edges there are four-cycles, so one cannot invoke that part of Theorem 6. Both \href{https://arxiv.org/pdf/2004.05150}{Longformer} and \href{https://arxiv.org/pdf/2007.14062}{Big Bird} combine types of edges. In particular the model masks [19,20] cannot generally be treated as one star. For a tree with no common center, or any four-cycle-free nonstar expander, Theorem 6 rules out equality at $P+1$ for every $d\ge2$.
\subsection{A complete classification at hidden dimension two}
Let \(e=|E|>0\), \(P=ed\), \(R=P+1\) and \(d\ge2\). In the real model of Theorem 6 write each unit tight-frame row as \[
       g_i=x_i\otimes h_i,\qquad x_i\in\mathbb R^E,\quad h_i\in\mathbb R^d .
\] Both factors have norm one. The mask restriction says that the support of \(x_i\) is a rectangle inside \(E\). By changing signs in the first factors we can arrange \[
 \langle x_i,x_j\rangle\langle h_i,h_j\rangle=-1/P\quad(i\ne j),
 \qquad \sum_i g_i=0 .
 \tag{F1}
\] Indeed the complementary projection of the scaled Gram matrix has rank one and diagonal \(1/R\). Sign its generator to be constant. In particular no pair in either factor is orthogonal.

\textbf{Lemma.} The hidden directions are pairwise distinct as real projective points.

Suppose \(h_i=h_j\) after changing both factors' signs in a term. Then \(x_i\ne x_j\). For every \(k\) outside the pair, (F1) gives \(\langle x_i-x_j,x_k\rangle=0\). Any nonzero \(b\perp h_i\) makes \((x_i-x_j)\otimes b\) orthogonal to the whole frame. This contradicts spanning.

\textbf{Theorem 11.} When \(d=2\), equality at \(P+1\) holds exactly for a full rectangle after discarding isolated vertices, with no hypothesis about four-cycles.

To see this, pick two disjoint sets \(I,J\) of \(e\) rows each. The \(e\times e\) cross matrix \((\langle x_i,x_j\rangle)_{I,J}\) has full rank. By (F1) it is a nonzero multiple of the entrywise reciprocal of \((\langle h_i,h_j\rangle)_{I,J}\). Choose a rotated basis avoiding zero coordinates on all hidden directions. Up to nonzero row and column scalings the reciprocal matrix has entries \(1/(z_i-y_j)\), where \(z_i\) are the negative reciprocal slopes on \(I\) and \(y_j\) are the slopes on \(J\), with an immaterial common sign. The slopes are distinct within each set and the two lists are disjoint by nonorthogonality. The Cauchy matrix is invertible. A linear combination of its columns vanishing at all \(z_i\) is a rational function with numerator degree at most \(e-1\) and \(e\) distinct zeros. Each pole coefficient must vanish.

Since \(R=2e+1\), every set of \(e\) rows has such a disjoint partner. Thus every \(e\) of the \(x_i\)'s span \(\mathbb R^E\). Each edge coordinate occurs on at least \(R-(e-1)=e+2\) rows. Every two edges therefore occur together. Rectangular support forces both cross edges as well. Take any nonisolated left and right vertices and use their incident edges to conclude they are adjacent. Sufficiency is the full rectangle construction in Theorem 6.

This covers arbitrary sparse masks with cycles at \(d=2\), including a global token with local windows whenever the resulting mask remains incomplete. A positive gap is quantified below.
\subsection{An obstruction in arbitrary hidden dimension}
Suppose two sets of edges \(A,B\subseteq E\) cover \(E\), both have private edges, \(|A\cap B|\le2\), and \textbf{each allowed rectangle is contained in one of the two sets}. Then for every \(d\ge2\), equality at \(P+1\) is impossible.

Assign frame rows to \(I,J\) according to these two sets, breaking ties arbitrarily. For a private edge of \(A\), restriction of the tight-frame identity shows the hidden vectors on its rows span all \(d\) dimensions. By (F1) the corresponding weighted sum of the hidden vectors vanishes with nonzero weights on their support. Thus \(|I|\ge d+1\), and similarly for \(J\). The matrix \(M=(\langle x_i,x_j\rangle)_{I,J}\) has rank at most two because only shared coordinates contribute. It has no zero entry. No two of its rows or columns can be proportional. Otherwise the entrywise reciprocal would contain proportional rows or columns, contradicting the lemma and the spanning property on the opposite side via (F1). Rank one is therefore impossible. At rank two, write \(M=UV^\top\) with two-column factors of full rank. Neither set of rows has proportional pairs, and all cross inner products are nonzero. Applying the preceding Cauchy argument to the two factors of \(M\) shows its entrywise reciprocal has rank \(\min(|I|,|J|)>d\). This contradicts (F1).

A concrete example with cycles is a four-cycle with an extra pendant edge incident to a cycle vertex. Take the cycle as one part and the three-edge star at that vertex as the other. They overlap in two edges and all rectangles satisfy the hypothesis. A full classification for arbitrary \(d>2\) and all cyclic masks remains open here.
\subsection{A quantitative gap for incomplete masks}\label{gap}
Use the real, centered orthonormal feature and conditional gain hypotheses of Theorem 6. Discard isolated vertices and suppose the nonempty bipartite mask \(E\) is incomplete. Let \(e=|E|\), \(P=2e\), \(R=P+1\), \(v=v_0>0\). Define \[
 \delta=\frac1{8P\sqrt R},\qquad
 \eta_0=\frac{\delta^{2(e-1)}}{64 e^2 P^2},\qquad
 \gamma=\frac R{R+vP},\quad l=\frac P{R+vP}.
\] Then the normalized population loss obeys the following deliberately conservative bound. \[
 L_R\ \ge\ \frac{vP}{R+vP}
 +\frac1P\min\left\{
 \frac{v l^2}{4},\
 \frac{(1-\gamma)l}{576e^2},\
 \left(\frac{l\eta_0}{2(1+\sqrt{R/v})}\right)^2,\
 (1-\gamma)l\left(\frac{\eta_0}{64R\sqrt e}\right)^4
 \right\} .
 \tag{G1}
\] Its size is too small for quantitative performance prediction. Its role is to make the obstruction explicit even before passing to a compactness argument.
\noindent\textbf{A gap for the frame equation.}
Write \(G\) for the \(R\times P\) matrix of unit rows \(g_i=x_i\otimes h_i\) in \(\mathbb R^E\otimes\mathbb R^2\). Both factors are unit and each \(x_i\) has rectangular support contained in \(E\). Suppose \(\eta=\|G^\top G-(R/P)I\|_{\rm op}<\eta_0\). Then \(G\) has rank \(P\). With a unit generator \(a\) of its one-dimensional left kernel, change row signs to have \(a_i\ge0\). The nonzero spectral values give \[
 \|GG^\top-(R/P)(I-aa^\top)\|_{\rm op}\le\eta .
\] The diagonal gives \(|(R/P)a_i^2-1/P|\le\eta\). Taking geometric means for each pair yields \[
       |\langle g_i,g_j\rangle+1/P|\le2\eta \quad(i\ne j).
       \tag{G2}
\] In particular \(|\langle h_i,h_j\rangle|\ge 1/(2P)\).

The hidden projective directions are quantitatively separated. Choose any two, changing both factors' signs in one row so \(h_i^\top h_j\ge0\). Put \(D=\|h_i-h_j\|\) and \(u=x_i-x_j\). By (G2), \(\|u\|\ge\sqrt2\). For \(k\notin\{i,j\}\), subtract the two pair comparisons to obtain \[
             |\langle u,x_k\rangle|\le 2P(4\eta+D).
\] Take a unit \(b\perp h_i\). The row response on \(u\otimes b\) is zero at \(i\), at most \(2D\) in magnitude at \(j\), and at most \(2P(4\eta+D)\) elsewhere. Since its squared norm is at least \((R/P-\eta)\|u\|^2\ge1\), necessarily \(D\ge1/(2P\sqrt R)-4\eta\ge1/(4P\sqrt R)\). Consequently \(|\det(h_i,h_j)|\ge D/\sqrt2\ge\delta\) for every pair.

For any disjoint sets \(I,J\) of \(e\) rows form the Cauchy-type matrix \(C_{ij}=1/\langle h_i,h_j\rangle\). Its determinant in absolute value is \[
       \frac{\prod_{i<i'\in I}|\det(h_i,h_{i'})|
             \prod_{j<j'\in J}|\det(h_j,h_{j'})|}
             {\prod_{i\in I,j\in J}|\langle h_i,h_j\rangle|}.
\] This is the Cauchy determinant after the same projective slope changes as in Theorem 11. Equivalently clear denominators in \(\det(1/(z_i-y_j))\). The resulting polynomial alternates in each list and has exactly the degree of the product of the two Vandermondes. Its constant multiplier has magnitude one by taking successive residues at \(z_i=y_i\). Applying the formula to each cofactor and canceling common products bounds every entry of \(C^{-1}\) by \(\delta^{-2(e-1)}\). In particular its least singular value is at least \(\delta^{2(e-1)}/e\).

The matrix of \(\langle x_i,x_j\rangle\) on \(I\times J\) differs in operator norm from \(-C/P\) by at most \(4eP\eta\) by (G2). This is smaller than the least singular value of \(C/P\) by the definition of \(\eta_0\). Every \(e\) of the \(x_i\)'s must therefore span \(\mathbb R^E\), since a disjoint partner always exists. Every edge occurs on at least \(R-e+1=e+2\) rows. Every two edges share a row, so the rectangle condition forces the mask to be full. This contradiction proves \(\eta\ge\eta_0\).
\noindent\textbf{From excess risk to nearly tight rows.}
After projection to feature spans, use the \textbf{unnormalized} target tensor \(T\) of norm \(\sqrt P\). Write the nominal output tensor \(B=\sum_i a_i Z_i\) with \(a_i\ge0\) and \(Z_i=A_i\otimes B_i\otimes C_i\) unit rank-one atoms. Here \(A_i,B_i,C_i\) separately have Frobenius norm one and \(C_i\) is zero outside the mask. Zero coefficients may use arbitrary directions. The correlation \(u_i=\langle T,Z_i\rangle=\langle C_i,A_iB_i^\top\rangle\) is at most one. Write \(E_0\) for the excess unnormalized risk above \(P vP/(R+vP)\). Completing squares using \(v l=1-\gamma\) gives exactly \[
 E_0=\|B-\gamma T\|_F^2+v\sum_i(a_i-l)^2
                         +2(1-\gamma)\sum_i a_i(1-u_i).
\] Assume \(E_0\) is strictly less than the minimum in (G1). Thus \(a_i\ge l/2\) and \(1-u_i\le\rho=E_0/((1-\gamma)l)<1/(576 e^2)\).

Suppress the row index. The leading singular value of \(B_i\) is at least \(1-\rho\) since \(u_i\le\|A_iB_i^\top\|_F\le\|B_i\|_{\rm op}\). Choose corresponding unit vectors \(w,h\). We have \(\|B_i-wh^\top\|_F\le\sqrt{2\rho}\). Decomposing into its leading singular term and the remaining terms gives \(\|A_iB_i^\top\|_F^2\le\|A_i h\|^2+2\rho\). Hence \(\|A_i h\|^2\ge1-4\rho\). With \(z=A_i h/\|A_i h\|\), one obtains \(\|A_i-zh^\top\|_F\le\sqrt{8\rho}\). Also \(\|C_i-A_i B_i^\top\|_F\le\sqrt{2\rho}\) by correlation. The triangle inequality gives \(\|C_i-zw^\top\|_F\le6\sqrt\rho\).

Every forbidden coordinate of \(zw^\top\) therefore has magnitude at most \(6\sqrt\rho\). Remove entries of magnitude at most \(\sqrt6\,\rho^{1/4}\) from both \(z,w\), then renormalize them. Since the two sides have at most \(e\) nonisolated vertices each, removed norm on each side is at most \(\sqrt{6e}\,\rho^{1/4}<1/2\). The normalized vectors differ from the old ones in norm by at most twice that. The retained supports now form an allowed rectangle. With these normalized vectors \(z',w'\), use the ideal atom \[
           \widetilde Z_i=(z'h^\top)\otimes(w'h^\top)\otimes(z'w'^\top).
\] By the displayed estimates and telescoping products of unit factors, \(\|\widetilde Z_i-Z_i\|_F\le32\sqrt e\,\rho^{1/4}\). One can project away isolated input rows before all these steps, since this preserves the target and cannot increase risk.

Regroup indices as in Theorem 6, restricting to the \(P\) allowed coordinates on both sides. The ideal atoms become \(g_i g_i^\top\) with \(g_i=(z'\otimes w')\otimes h\) on the allowed support. The target becomes \(I_P\). Restriction and reshaping do not increase Frobenius norm. Thus \[
 \left\|\sum_i g_ig_i^\top-\frac RP I_P\right\|_{\rm op}
 \le\frac{\sqrt{E_0}+\sqrt{R E_0/v}}{l}
                       +32R\sqrt e\,\rho^{1/4}<\eta_0.
\] The first part forbids this. Hence (G1) holds for every deterministic schedule and also after averaging over independent choices. This bound is intended for the specified gain-noise model of pre-softmax scores.
\subsection{The scalar bilinear oracle}
For a normalized scalar two-view target \(x^\top T y\), singular values \(s_1\ge\cdots\ge s_D\ge0\), and \(R\) noisy products of gain variance \(v_0>0\), the exact population optimum is \[
  \min_{z_i\ge0,\ z_i=0\ (i>R)}
     \sum_i(s_i-z_i)^2+\frac{v_0}{R}\big(\sum_i z_i\big)^2
   =\sum_i s_i(s_i-z_i^*),
\] where \(z_i^*=(s_i-\lambda)_+\) for \(i\le R\) and zero otherwise, with \(\lambda=(v_0/R)\sum_i z_i^*\). This is familiar from matrix factorization with dropout, as in [17,18], especially \href{https://proceedings.mlr.press/v80/mianjy18b/mianjy18b.pdf}{Mianjy, Arora and Vidal}. It is included to identify the correct experimental baseline.

Project onto the two feature spans as in Theorem 4, then use rank at most \(R\), the nuclear norm triangle inequality, Cauchy--Schwarz and singular-value alignment. The displayed optimization follows as a lower bound, and its derivative conditions give the stated solution. Attainment uses an \(R\)-square orthogonal matrix with constant diagonal after conjugating \(\operatorname{diag}(z^*)\), padded or restricted to length \(R\). Such a basis exists by selecting a unit vector whose quadratic form is the average eigenvalue, restricting to its orthogonal complement and iterating. Rotate the two square-root SVD factors on the right by this common matrix. Every atom norm becomes \(\sum z_i^*/R\) while the desired matrix is unchanged. If the rank cap does not bind, the threshold obeys $\sum_i(s_i/\lambda-1)_+=R/v_0$, the water-filling formula of Corollary 5. In general the nuclear relaxation alone can miss the finite rank restriction. A literal schedule of integer counts \(r_i\) along separate singular axes instead has best risk \(\sum_i v_0 s_i^2/(v_0+r_i)\) with \(\sum r_i=R\), by scalar shrinkage. The two optima can differ.
\subsection{Paired SGD experiment}
The network output is $\sum_{r=1}^R\xi_r(A^\top x)_r(B^\top y)_r$, a multiplicative gate with two separate views. The target is an orthogonally rotated \(8\times8\) matrix with singular values proportional to $(1,.8,.6,.45,.35,.25,.15,.1)$, normalized to unit Frobenius norm. The inputs are two fresh independent isotropic sign vectors per example. Every fit uses two unconstrained factors, minibatches of 128 and 6,000 plain SGD steps. We minimize squared loss on clean target labels. Factor entries start as iid $N(0,.11^2)$ and the step size is $.055/(1+t/600)$ at step $t$ starting at zero, multiplied by $1/4$ for $t\ge5000$. For each width and seed, dropout-on and dropout-off training share the inputs and initial factors. In the main comparison, \textbf{all} trained models face independent test-time inverted dropout with keep probability \(1/2\). The table gives exact population mean squared losses averaged over three seeds. The final column is the coefficient of variation across final product norms, averaged over dropout-trained fits.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrr}\toprule
Width & Optimum & Integer axes & Dropout SGD & Plain SGD & Atom CV\\
\midrule
2 & .657025 & .661157 & .657853 & .998372 & .03569\\
4 & .509427 & .517906 & .509650 & .963081 & .01217\\
8 & .364743 & .372245 & .364926 & .799828 & .00769\\
12 & .286674 & .290806 & .286851 & .638965 & .01142\\
16 & .236993 & .238499 & .237174 & .505778 & .01061\\
\bottomrule\end{tabular}\end{center}
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{dropout.pdf}
\caption{Matched bilinear fits with dropout at evaluation. Each point averages three seeds. The left panel compares the population risks. The right panel subtracts the rank-constrained optimum. The fitted dropout model is closer to that optimum than the best integer replication of singular axes at every width tested.}
\end{figure}

Across the fifteen dropout-trained fits the largest observed excess over the continuous oracle was .002052. The average per-atom squared loading outside the largest left singular direction ranged from .313 to .427 across widths. The learned solutions mixed directions and nearly equalized product norms. Literal axis replication would miss that behavior. At width eight the numerical rank at singular-value threshold .02 was five versus six positive oracle coefficients. Small risk excess does not certify exact rank recovery.

A negative control removes dropout at test. At width 16 the dropout-trained mean clean error was .07449 versus essentially zero for ordinary training. This experiment shows specialization to the specified gain process. It demonstrates neither an accuracy improvement for ordinary inference nor that the same behavior persists with a SwiGLU nonlinearity or on language models.

The independent validation recomputes continuous optima by bisection, integer optima by dynamic programming, and exact population risk from saved factors. It also draws 65,536 fresh input and dropout examples per fit. The maximum absolute deviation from the exact risk in units of that fit's empirical standard error was 2.087. The actual training traces and factors, validation statistics and seeds are included. No checkpoint or initialization was selected for performance.

\section{Limits and tests that could change the conclusion}\label{limits-and-tests-that-could-change-the-conclusion}

\begin{itemize}
\tightlist
\item
  \textbf{The observation matters.} Training on scalar probes is weaker than having every output, a noiseless algebraic oracle, adaptively chosen inputs or sign constraints tied across examples. Section~\ref{comp} quantifies the change under a factorized sign law. The sample converse uses additive observational noise at fixed positive variance.
\item
  \textbf{The independence matters.} Perfectly shared input rows collapse a whole score table to a scalar. If a gate can inspect all views before choosing its scale, it can compute the answer and use identity factors. If two replica gains are \(1+Z\) and \(1-Z\), averaging cancels their errors exactly. Independent dropout cannot do that.
\item
  \textbf{The cost matters.} A linear readout can be dense. Counting a product as one operation can be generous to these constructions. Conversely an exact nonlinear decoder could perform new cross-view computation. We do not prove a converse in that model. The energy bound should not be applied to quantized inference without a model of gain correlation and data dependence.
\item
  \textbf{The emergent law is specific.} Geometry affects exact finite-width equality and noiseless contraction. In the repeated, noisy regime, incidence patterns obeying the copy condition share the same information tail to the stated order. The input dimensions required by those patterns can differ. The result concerns product count only.
\item
  \textbf{What remains open.} With fixed noise, execution of the compositional rules retains the same half-logarithmic width correction at fixed positive sample margin. When variance decreases, our exact crossover concerns a specified recursive dictionary. The unrestricted optimal crossover to noiseless rank is unresolved. Likewise the sharp compositional sample law across disconnected inputs and the general mask classification at hidden dimension above two remain open.
\end{itemize}

\section*{Reproduction}\label{reproduction}

The companion archive includes the complete Python programs, intermediate tables, search log and a guide to rerunning all tests. We used Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0, with a single numerical thread and assertions enabled. No external dataset or pretrained weights are needed. The first series of tests evaluates a specified moment learner and replication schedule. The additional experiments include recursive spectral calculations, exact small posterior calculations and a paired bilinear learner. The scripts and numerical outputs are separated by experiment. These tests do not measure the finite-sample minimax value, total computation savings or end-to-end learning in a large network.

\section*{References}
\small\renewcommand{\labelenumi}{[\arabic{enumi}]}\label{references}

\begin{enumerate}
\def\labelenumi{[\arabic{enumi}]}
\item
  H. Derksen. \href{https://arxiv.org/abs/1308.3860}{On the Nuclear Norm and the Singular Value Decomposition of Tensors}. Definition 1.4, Theorems 1.6 and 1.9, Proposition 3.3.
\item
  Z. Dai and L.-H. Lim. \href{https://arxiv.org/abs/2207.08769}{Numerical stability and tensor nuclear norm}.
\item
  P. Mianjy and R. Arora. \href{https://arxiv.org/abs/1905.11887}{On Dropout and Nuclear Norm Regularization}. ICML 2019.
\item
  M. Liu. \href{https://arxiv.org/abs/2612.21447}{Precision Complexity of Algebraic Computation}. December 14, 2026. Sections 2--3 and supplementary material on independent dropout.
\item
  S. Xie et al.~\href{https://arxiv.org/abs/2609.26077}{Fast Matrix Multiplication in fp8}. September 2026.
\item
  V. Strassen. Asymptotische Abschätzungen in Shannons Informationstheorie. 1962. See also the fixed-length coding comparison in {[}8{]}.
\item
  I. Kontoyiannis and S. Verdú. \href{https://arxiv.org/abs/1212.2668}{Lossless Data Compression at Finite Blocklengths}.
\item
  Y. Sakai and V. Y. F. Tan. \href{https://arxiv.org/abs/2003.05545}{Asymptotic Expansions of Smooth Rényi Entropies and Their Applications}. Theorem 1 and Remark 2.
\item
  N. Serdyukova. \href{https://arxiv.org/abs/math/0701058}{Dependence on the Dimension for Complexity of Approximation of Random Fields}. Theorem 2.1. The average-case tensor approximation problem there has a different information model.
\item
  H. Wang et al.~\href{https://arxiv.org/abs/1806.04090}{ATOMO}. Atomic sampling and communication-efficient learning.
\item
  Y. Nam, N. Fonseca, S. H. Lee, C. Mingard and A. A. Louis. \href{https://arxiv.org/abs/2404.17563}{An exactly solvable model for emergence and scaling laws in the multitask sparse parity problem}. NeurIPS 2024.
\item
  C. Chang, S. Draper and A. Sahai. \href{https://arxiv.org/abs/cs/0610144}{Lossless coding for distributed streaming sources}. Corollary 2.
\item S. Xie et al. \href{https://arxiv.org/abs/2612.50850}{The Gauge of Low-Precision Fast Matrix Multiplication}.
\item M. Berta, F. G. S. L. Brandão and C. Hirche. \href{https://arxiv.org/abs/1709.07268}{On Composite Quantum Hypothesis Testing}.
\item J. Scarlett, V. Y. F. Tan and G. Durisi. \href{https://arxiv.org/abs/1512.06618}{The Dispersion of Nearest-Neighbor Decoding for Additive Non-Gaussian Channels}.
\item I. Nourdin, G. Peccati and G. Reinert. \href{https://arxiv.org/abs/0904.1153}{Invariance principles for homogeneous sums}.
\item J. Cavazza et al. \href{https://arxiv.org/abs/1710.03487}{An Analysis of Dropout for Matrix Factorization}.
\item P. Mianjy, R. Arora and R. Vidal. \href{https://proceedings.mlr.press/v80/mianjy18b.html}{On the Implicit Bias of Dropout}.
\item I. Beltagy, M. E. Peters and A. Cohan. \href{https://arxiv.org/abs/2004.05150}{Longformer}.
\item M. Zaheer et al. \href{https://arxiv.org/abs/2007.14062}{Big Bird}.
\end{enumerate}

\end{document}